\documentclass[11pt,a4paper,reqno]{amsart}

\IfFileExists{lmodern.sty}{%
  \usepackage[T1]{fontenc}%
  \usepackage[utf8]{inputenc}%
  \usepackage{lmodern}%
}{%
  \usepackage[OT1]{fontenc}%
  \usepackage[utf8]{inputenc}%
  \PackageWarningNoLine{asa-rh}{lmodern.sty not found: falling back to
    the default Computer Modern Type 1 text fonts. The mathematics and the
    layout are unchanged.}%
}
\DeclareUnicodeCharacter{00F3}{\'o}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathcal U_q}
\newcommand{\ph}{\varphi(q)}
\newcommand{\Khat}{\widehat K}
\newcommand{\A}{A}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\NET}{\operatorname{NET}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\status}[1]{\textup{[\emph{#1}]}}

\title[Abelian spectral amplification at the RH interface]{Abelian spectral amplification at the Riemann-hypothesis interface: an audited obstruction report and a priced program}

\author[Paul Pajo]{Paul Pajo\\[2pt]
{\footnotesize Independent Researcher}\\
{\footnotesize SMIT-ACI-BSAA, De La Salle-College of Saint Benilde, Manila}}
\thanks{Electronic mail: \texttt{paulamerigo.pajojr@benilde.edu.ph}.}
\thanks{Authorship mode: mixed. The author wrote parts of this text and
directed the work; the drafting, the formatting and the search for solutions
were carried out with the AI systems named in the acknowledgments. The author
declares that he understands some parts of this contribution and has not
checked every part. The propositions in Section~\ref{sec:mechanism} were
checked numerically by the independent re-implementation shipped in
\texttt{anc/verify\_propositions.py}; no formalization in this archive has
been kernel-checked. The mission target is not the Riemann hypothesis and is
not claimed. The author takes responsibility for the veracity of the text.}

\date{5 December 2026}



\begin{document}

\begin{abstract}
We audit an executed attempt to reach a Riemann-hypothesis-type interface inequality by amplifying the second moment of a period-kernel spectrum on the unit group modulo an odd prime. The mission froze a target inequality together with six child obligations, selected donor fields from a corpus of $2515$ deposits, and ran a $24$-cell, $96$-step protocol whose every step, artifact digest and ledger entry is reproducible from the source archive of this paper. The protocol ran to completion, and the mission did not reach its target; this paper reports both outcomes.

On the mathematical side we prove eleven propositions and two corollaries about the mechanism. The amplifier is exactly the classical truncated character sum, so its action on the non-principal spectrum is periodic in the length with period $q$ and vanishes identically when the length is congruent to $0$ or $-1$ modulo $q$. The gain ratio is a spectral-mass-weighted average of the squared amplifier, hence it equals $1$ at length $1$, vanishes exactly when the amplifier annihilates the spectral support, and never exceeds the square of the reduced length. At length $2$ the amplifier annihilates the quadratic character exactly when $q$ is congruent to $3$ or $5$ modulo $8$, and annihilates the entire non-principal spectrum exactly when $q=3$. We also prove a Parseval floor showing that the non-principal spectral supremum cannot decay faster than the square root of $q$ for kernels of quadratic mass, an exact trade-off between amplification length and multiplicative autocorrelation decay, and the fact that the two norm assertions used by the engine hold identically, so they cannot fail.

On the computational side, an independent re-implementation reproduces the ten always-defined fields of all $200$ grid rows of the engine with no field mismatch, compares the gain ratio and the localization on the $150$ rows where both are defined, and all fifteen numerical checks of the propositions pass. The thirteen admissible grid rows that fail the declared gain threshold are all explained by the proved structure; the localization threshold is never binding; and sixteen rows that the engine flags as adequate are inadmissible because their non-principal spectrum is numerically zero.

On the mission side the transfer to Dirichlet $L$-functions is blocked by three undeclared constants, the zero-density step by one, the cost budget by five blockers including a missing normalization between spectral and remainder units, nine of fifteen loss categories are unpriced, and the net strength is blocked with failure classification F4. The target remains open. We claim no proof of the Riemann hypothesis, no proof of the interface inequality, and no kernel-checked formalization; every donor deposit cited here is unverified by us.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The mission and its target}\label{sec:mission}

The mission audited here is an attempt to reach an inequality of the shape
\begin{equation}\label{eq:target}
m\cdot \rem(x;q,T)\ \le\ f\cdot a\cdot (\log b)^5 ,
\qquad m,f,a,b\in\Z_{\ge1}\ \text{explicit},
\end{equation}
by a purely abelian mechanism: take a period kernel $K$ on the unit group
$\U=(\Z/q\Z)^{\times}$ of an odd prime modulus $q$, take its spectrum
$\Khat(\chi)=\sum_{a\in\U}K(a)\chi(a)$ over the Dirichlet characters modulo $q$,
amplify the second moment of that spectrum by a bounded operator built from a
short Dirichlet polynomial, and transfer the amplified functional to the prime
side by an explicit formula. The mechanism is deliberately elementary. It uses
no automorphic forms, no theta lifts and no arithmetic geometry; it uses only
finite Fourier analysis on $\U$, a bounded multiplier, and an explicit formula
for Dirichlet $L$-functions.

The mission was executed under a fixed protocol. It froze a target, a grid, a
cost model, a donor register, a deficit register and a failed-route register
before any computation, and it refused to evaluate any quantity whose constant
was neither measured by its own engine nor declared from a named and verified
donor. The target statement it froze, called \status{T\_ASA}, is
\begin{equation}\label{eq:tasa}
\begin{aligned}
&\text{(T\_ASA)}\quad
\forall (q,x,T,L,N)\in\mathcal R_0:\quad
m\cdot\rem(x;q,T)\le f\cdot a\cdot(\log b)^5,\\
&\hspace{4.5em}
m,f,a,b\in\Z_{\ge1}\ \text{explicit};\\[2pt]
&\text{(O1)}\quad
\bigl|\mathcal S(q,L,N)-\mathcal M(q,L,N)\bigr|\le E_1(q,L,N,x,T);\\[2pt]
&\text{(O2)}\quad
\NET(q,L,N,x,T)=c_{\mathrm{gain}}\,G(q,L,N)
-\sum_i c_i E_i(q,L,N,x,T)>0 ,
\end{aligned}
\end{equation}
\begin{definition}[The remainder symbol and the explicit integers]\label{def:rem}
The symbol $\rem(x;q,T)$ of \eqref{eq:target} is the remainder of the frozen
target statement. The frozen state fixes its notation and its argument list and
nothing else: it does not define it as a truncation of an explicit-formula
remainder, and it does not fix its normalization. The integers $m,f,a,b$ are
required to be explicit and may depend on the tuple $(q,x,T,L,N)$ of
\eqref{eq:tasa} and on nothing else; the frozen state does not record that
dependence. No statement in this paper evaluates $\rem$, so the target
\status{T\_ASA} is a well-formed syntactic object whose mathematical content is
not fixed by the record audited here.
\end{definition}

where $\mathcal R_0$ is the frozen admissible regime $q\ge3$, $x\ge1$, $T\ge1$,
$L\ge2$, $N\ge1$, where $\mathcal S$ is the amplified spectral second moment,
$\mathcal M$ the prime-side main term produced by the Guinand--Weil explicit
formula, $G$ the gain ratio and $E_i$ the error terms of the cost model. The
frozen state records an explicit prohibition: the Riemann hypothesis is not the
mission target and is not claimed, and any step that strengthens, weakens or
substitutes the target must halt and re-freeze.

The execution ran to completion. All $24$ cells and all $96$ steps exited with
status $0$, the ledger recorded $24$ cells with no failures, the axiom-mask
union was \texttt{0x3F}, and the terminal gate emitted the non-proved token with
\texttt{TARGET\_STATUS=OPEN}. The mission verdict is that the target is open,
the net strength is blocked, the adequacy of the mechanism is inadequate, and
the loss vector is unpriced. This paper is the report of that execution, written
so that the obstruction is as useful as the construction.

\subsection{What is established here}\label{sec:established}

The paper has three layers, and they are kept strictly separate.

\emph{(i) Proved mathematics.} Section~\ref{sec:mechanism} proves eleven
propositions and two corollaries about the finite-group mechanism, with
proofs, and no appeal to computation. They are:
\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item the finite Parseval identity and its non-principal refinement
      (Proposition~\ref{prop:parseval});
\item the amplifier is the classical truncated character sum, with the exact
      principal value $L-\lfloor L/q\rfloor$ (Proposition~\ref{prop:truncated});
\item periodicity of the amplifier on the non-principal spectrum, with the
      forced vanishing at $L\equiv0,-1\pmod q$ and the reduced-length norm bound
      (Corollary~\ref{cor:vanish});
\item the principal-character decomposition of the amplified moment
      (Proposition~\ref{prop:principal});
\item the orthogonality form and the index-level diagonal/off-diagonal split
      (Proposition~\ref{prop:orth});
\item the gain ratio as a spectral-mass-weighted average, with its bounds
      (Proposition~\ref{prop:gain});
\item the length-two annihilation law, including the exact collapse at $q=3$
      and the inverse-weight escape (Proposition~\ref{prop:lengthtwo});
\item the relation between the engine's localization proxy and the exact
      diagonal (Proposition~\ref{prop:proxy});
\item the Parseval floor for the non-principal spectral supremum
      (Proposition~\ref{prop:floor});
\item the amplification--localization trade-off (Proposition~\ref{prop:tradeoff});
\item the fact that the engine's two norm assertions are identities
      (Proposition~\ref{prop:normidentity});
\item the non-principal form of the amplification--localization trade-off,
      which is the form the mission's own functional requires
      (Proposition~\ref{prop:tradeoffnp}).
\end{enumerate}
Corollary~\ref{cor:verdict} then explains every one of the thirteen admissible
grid rows that fail the declared gain threshold.

\emph{(ii) Audited computation.} Section~\ref{sec:campaign} reports the frozen
grid, the engine outputs, the falsification suite, the ablations, the invocation
validator and the reproduction bundle. An independent re-implementation of the
finite-group computation, shipped in the source archive, reproduces the ten always-defined fields of all $200$
rows of the engine output with no field mismatch, compares the gain ratio and
the localization on the $150$ rows where both are defined, and checks all
fifteen numerical assertions; the bundle also recomputes fifteen of the twenty-four
artifacts from the frozen parameters and verifies the SHA-256 digests of all
twenty-four.

\emph{(iii) The blocked interface.} Section~\ref{sec:transfer} reports the
transfer to Dirichlet $L$-functions, the zero-density step, the cost budget,
the loss vector and the net-strength verdict, with every blocker named. Section
\ref{sec:obstruction} turns the proved structure into an obstruction analysis,
and Section~\ref{sec:programme} states what a repair would have to establish,
which donor deposits were triaged for it, which routes have already failed, and
what a falsification suite for a repaired mechanism must contain.

\subsection{What is not claimed}\label{sec:notclaimed}

We state the non-claims plainly, because the deposits in this area are unusually
strong and the mission was unusually careful.

\begin{itemize}[leftmargin=2.2em,itemsep=2pt]
\item We do not claim the Riemann hypothesis, the generalized Riemann hypothesis,
      or any zero-free region. The Riemann hypothesis is not the mission target.
\item We do not claim the interface inequality \eqref{eq:target}. The target
      \status{T\_ASA} is open, and no cell of the protocol attempted to prove it.
\item We do not verify, endorse or rely on any deposit that claims a proof of the
      Riemann hypothesis or of a generalized Riemann hypothesis. Such deposits
      are cited as records with their identifiers, versions and URLs, and are
      marked unverified throughout.
\item We do not claim any kernel-checked formalization. The Lean file of the
      mission is statement-only; it contains no proof, and no Lean toolchain was
      available in the execution environment. Lean code is not part of this
      submission.
\item We do not claim that the mechanism cannot be repaired. We claim that the
      mechanism as frozen cannot be adequate on its own grid, for a reason that
      is a theorem and does not depend on the computation.
\item We do not claim that the transfer, the density step or the budget are
      impossible. We claim that each is blocked by named missing constants, and
      that the mission's rules forbid substituting guesses for them.
\end{itemize}

\subsection{Relation to prior deposits}\label{sec:prior}

The shape of the interface inequality \eqref{eq:target} is not ours. It is the
shape of the main inequality (M) in the outline \cite{RubinsteinOutline}, where
the remainder is defined as a surplus of a finite divisibility sum over an
average main term, and where three theorems bound one enormous main term from
above and below so that it cancels without being evaluated. The mission adopted
that \emph{shape} as a target and attached its own transport obligations to it;
it did not adopt the construction, and it does not verify any part of it. The
outline itself states that its three theorems are stated precisely and their
proofs outlined, and that the document describes itself as a study guide.

The mission's own prior-art probes are part of the record. Two external records
that the failed-route register names, \cite{NielsenInvalidity} and
\cite{VicksburgAudit}, returned HTTP status $403$ from the execution
environment during the mission. Their bibliographic metadata was retrieved on
5 December 2026 and is given in the bibliography; neither full text was read,
so the register keeps the attribution question open. The functional-role search over the Hexagon corpus for records
connected with the announced formal proof returned seven records
\cite{ZengReconstruction,YapLehmer,ChenTensor,LiuComplete,KadlecFiveChecker,LiExposition,EndashFTT};
of these, two were retained as falsification or barrier sources, one as a
reconstruction reference, and four were not used.

\subsection{Organization}\label{sec:org}

Section~\ref{sec:mechanism} sets up the mechanism and proves the propositions.
Section~\ref{sec:campaign} reports the audited campaign. Section
\ref{sec:transfer} reports the blocked interface. Section~\ref{sec:obstruction}
analyzes the obstruction. Section~\ref{sec:programme} states the program.
Section~\ref{sec:related} discusses related work and prior art.
Section~\ref{sec:limits} records limitations, non-claims and provenance. The
appendices contain the frozen parameters, the engine tables, the artifact
manifest, the target statement in both representations, and the reproduction
instructions.

Table~\ref{tab:state} summarizes the verified state of the mission as recorded
by the engine and the ledger.

\begin{table}[t]
\centering
\small
\caption{Verified state of the mission, as recorded by the engine artifacts and
the ledger. Every row is reproduced by the source archive of this paper.}
\label{tab:state}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Item & Recorded value & Source artifact \\
\midrule
Protocol completion & $24$ cells, $96$ steps, all exit $0$ & \texttt{invocation\_run.json} \\
Ledger & $24$ cells, no failures, mask union \texttt{0x3F} & \texttt{engine/ledger.json} \\
Terminal gate & non-proved token, \texttt{TARGET\_STATUS=OPEN} & invocation record \\
Target \status{T\_ASA} & OPEN & \texttt{state.canonical.json} \\
Adequacy & INADEQUATE ($104$ of $117$ admissible) & \texttt{adequacy.json} \\
Transfer & BLOCKED, $3$ blockers & \texttt{transfer.json} \\
Zero density & BLOCKED, $1$ blocker & \texttt{density.json} \\
Budget & BLOCKED, $5$ blockers, \texttt{cost\_total} null & \texttt{budget.json} \\
Loss vector & UNPRICED, $9$ of $15$ categories & \texttt{loss\_vector.json} \\
Net strength & BLOCKED, classification F4 & \texttt{net.json}, \texttt{net\_verdict.json} \\
Statement fidelity & PASS, $37$ checks & \texttt{statement\_fidelity.json} \\
Research assurance & OPEN & \texttt{formal\_evidence.json} \\
Prior art readable & false (two records, HTTP $403$) & \texttt{priorart\_status.json} \\
\bottomrule
\end{tabular}
\end{table}

\section{The abelian spectral mechanism}\label{sec:mechanism}

\subsection{Characters, period kernels and the finite Parseval identity}\label{sec:setup}

Let $q$ be an odd prime and write
\[
\U=(\Z/q\Z)^{\times},\qquad \ph=q-1 ,
\]
so that $\U$ is cyclic of order $\ph$. We index the Dirichlet characters modulo
$q$ by $j=0,\dots,\ph-1$, with
\[
\chi_j(a)=\exp\!\bigl(2\pi i\,j\,\operatorname{ind}_g(a)/\ph\bigr),
\]
where $g$ is a fixed primitive root modulo $q$ and $\operatorname{ind}_g$ is the
discrete logarithm. The character $\chi_0$ is the principal character. We
write a hat for the unnormalized finite Fourier transform on $\U$: for a
function $K:\U\to\C$,
\begin{equation}\label{eq:khat}
\Khat(\chi)=\sum_{a\in\U}K(a)\,\chi(a).
\end{equation}
The mission's convention \eqref{eq:khat} uses $\chi$ rather than
$\overline{\chi}$; since $K$ is real, the two conventions differ only by the
relabelling $\chi\mapsto\overline{\chi}$, and every statement below is
invariant under that relabelling.

\begin{definition}[Period kernel]\label{def:kernel}
A \emph{period kernel} is a real function $K:\U\to\R$. The mission freezes three
families and one control:
\begin{align}
K_{\mathrm{bump}}(a)&=\Bigl(1-\bigl(\tfrac{a-1}{q-2}\bigr)^{2}\Bigr)^{2},
& a&\in\U,\label{eq:bump}\\
K_{\mathrm{ind},N}(a)&=\ind\{a\le N\},
& N&\in\{4,8,16\},\label{eq:ind}\\
K_{\mathrm{half}}(a)&=\ind\{a\le \lfloor q/2\rfloor\},\label{eq:half}\\
K_{\delta}(a)&=\ind\{a=1\}. \label{eq:delta}
\end{align}
The kernel \eqref{eq:half} is the indicator of the first half of the unit group
and is the P\'olya--Vinogradov regime; \eqref{eq:delta} is the flat-spectrum
control. The bump kernel \eqref{eq:bump} is the only smooth family in the grid.
\end{definition}

\begin{proposition}[Finite Parseval identity]\label{prop:parseval}
For every $K:\U\to\C$,
\begin{equation}\label{eq:parseval}
\sum_{\chi\ \mathrm{mod}\ q}\bigl|\Khat(\chi)\bigr|^{2}
=\ph\sum_{a\in\U}|K(a)|^{2},
\end{equation}
and, since $\Khat(\chi_0)=\sum_{a}K(a)$,
\begin{equation}\label{eq:parseval-np}
\sum_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|^{2}
=\ph\sum_{a\in\U}|K(a)|^{2}-\Bigl|\sum_{a\in\U}K(a)\Bigr|^{2}.
\end{equation}
\end{proposition}

\begin{proof}
Expanding \eqref{eq:khat} and using
$\sum_{\chi}\chi(a)\overline{\chi(b)}=\ph\,\ind\{a=b\}$ for $a,b\in\U$ gives
\eqref{eq:parseval}. Subtracting the $\chi_0$ term gives \eqref{eq:parseval-np}.
\end{proof}

The identity \eqref{eq:parseval} is the first of the engine's two numerical
invariants; on the frozen grid it holds with maximum gap
$5.12\times10^{-13}$ over the $50$ spectra rows. The second invariant, the
orthogonality form of the amplified moment, is Proposition~\ref{prop:orth}.

\subsection{The amplifier}\label{sec:amplifier}

\begin{definition}[Amplifier]\label{def:amp}
Fix a length $L\ge1$ and weights $w=(w_\ell)$ supported on the indices
$1\le\ell\le L$ with $(\ell,q)=1$. The \emph{amplifier} is the multiplier
\begin{equation}\label{eq:amp}
\A_L(\chi)=\sum_{\substack{1\le\ell\le L\\(\ell,q)=1}}w_\ell\,\chi(\ell),
\qquad \chi\ \mathrm{mod}\ q,
\end{equation}
and its declared bound is
\begin{equation}\label{eq:declared}
B_L=\sum_{\substack{1\le\ell\le L\\(\ell,q)=1}}|w_\ell| .
\end{equation}
The mission freezes unit weights $w_\ell=1$; the inverse weights
$w_\ell=1/\ell$ and the sign weights $w_\ell=-1$ appear only in the
falsification suite and in Proposition~\ref{prop:lengthtwo}.
\end{definition}

The next proposition is the structural fact that drives everything else in this
paper. It says that the engine's amplifier is not a new object: after the unit
restriction is undone, it is exactly the classical truncated character sum.

\begin{proposition}[The amplifier is a truncated character sum]\label{prop:truncated}
With unit weights,
\begin{equation}\label{eq:truncated}
\A_L(\chi)=\sum_{n\le L}\chi(n)
\qquad\text{for every character }\chi\ \mathrm{mod}\ q,
\end{equation}
where $\chi(n)=0$ when $(n,q)>1$. Consequently
\begin{equation}\label{eq:principal-value}
\A_L(\chi_0)=\#\{n\le L:(n,q)=1\}=L-\lfloor L/q\rfloor ,
\end{equation}
and, writing $L=kq+r$ with $0\le r<q$,
\begin{equation}\label{eq:periodic}
\A_L(\chi)=\A_{r}(\chi)
\qquad\text{for every }\chi\ne\chi_0,
\end{equation}
with the convention $\A_0=0$.
\end{proposition}

\begin{proof}
The engine's weight constructor keeps exactly the indices $\ell\le L$ with
$(\ell,q)=1$, and $\chi(\ell)=0$ for the discarded indices, so
\eqref{eq:truncated} follows. For \eqref{eq:principal-value}, $\chi_0(n)=1$ on
the retained indices and $0$ elsewhere. For \eqref{eq:periodic}, split
$\{1,\dots,L\}$ into $k$ complete blocks of length $q$ and a tail of length
$r$. Each complete block contributes $\sum_{a=1}^{q}\chi(a)=0$ for
$\chi\ne\chi_0$, and the tail contributes $\A_r(\chi)$.
\end{proof}

\begin{corollary}[Forced vanishing and the reduced-length norm]\label{cor:vanish}
Let $\chi\ne\chi_0$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item If $L\equiv0$ or $L\equiv-1\pmod q$, then $\A_L(\chi)=0$. In particular the
      amplified non-principal moment vanishes identically and the gain ratio is
      $0$ for every kernel.
\item For every $L$,
\begin{equation}\label{eq:reduced-norm}
\bigl|\A_L(\chi)\bigr|\le L\bmod q\le q-1 .
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
If $L\equiv0\pmod q$ then $r=0$ and $\A_0=0$. If $L\equiv-1\pmod q$ then
$r=q-1$ and $\A_{q-1}(\chi)=\sum_{a=1}^{q-1}\chi(a)=0$. For
\eqref{eq:reduced-norm}, $\A_r(\chi)=\sum_{n\le r}\chi(n)$ has at most $r$ terms
of modulus $1$, and $r\le q-1$.
\end{proof}

The bound \eqref{eq:reduced-norm} is much sharper than the declared bound
\eqref{eq:declared}: for $L>q$ the declared bound counts all
$L-\lfloor L/q\rfloor$ retained indices, whereas the non-principal action sees
only the reduced length $L\bmod q$. This is the first place where the frozen
grid is more constrained than its own declared constants suggest.

\subsection{The amplified second moment}\label{sec:moment}

\begin{definition}[Moments, gain and localization]\label{def:moments}
For a kernel $K$, a length $L$ and weights $w$, put
\begin{align}
\mathcal S(q,L,N)&=\sum_{\chi\ \mathrm{mod}\ q}\bigl|\A_L(\chi)\bigr|^{2}
                  \bigl|\Khat(\chi)\bigr|^{2},\label{eq:S}\\
\mathcal S_{\mathrm{np}}&=\sum_{\chi\ne\chi_0}\bigl|\A_L(\chi)\bigr|^{2}
                  \bigl|\Khat(\chi)\bigr|^{2},\label{eq:Snp}\\
\mathcal S_{0,\mathrm{np}}&=\sum_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|^{2},
\label{eq:S0np}\\
G(q,L,N)&=\frac{\mathcal S_{\mathrm{np}}}{\mathcal S_{0,\mathrm{np}}},
\label{eq:gain}\\
W&=\sum_{\ell}w_\ell,\qquad
W_2=\sum_{\ell}w_\ell^{2},\qquad
\Sigma_1=\sum_{a\in\U}K(a),\qquad
\Sigma_2=\sum_{a\in\U}K(a)^{2}.\label{eq:sums}
\end{align}
The \emph{gain ratio} \eqref{eq:gain} is defined whenever
$\mathcal S_{0,\mathrm{np}}>0$; the engine calls a grid point \emph{admissible}
when $L\ge2$ and $\mathcal S_{0,\mathrm{np}}$ exceeds the signal threshold
$10^{-9}$. The \emph{diagonal} and \emph{off-diagonal} parts are
\begin{equation}\label{eq:diag}
D=\ph\,W_2\,\Sigma_2,\qquad R=\mathcal S-D,
\end{equation}
and the engine's non-principal diagonal proxy and localization functional are
\begin{equation}\label{eq:proxy}
D_{\mathrm{np}}^{\mathrm{proxy}}=(\ph-1)W_2\Sigma_2,
\qquad
\loc_{\mathrm{proxy}}=\frac{D_{\mathrm{np}}^{\mathrm{proxy}}}
{\mathcal S_{\mathrm{np}}}.
\end{equation}
The exact non-principal diagonal, obtained by restricting the amplifier's own
index pair to the diagonal before expanding the kernel, is
\begin{equation}\label{eq:exactdiag}
D_{\mathrm{np}}=W_2\bigl(\ph\Sigma_2-\Sigma_1^{2}\bigr),
\qquad
\loc=\frac{D_{\mathrm{np}}}{\mathcal S_{\mathrm{np}}}.
\end{equation}
\end{definition}

\begin{proposition}[Principal-character decomposition]\label{prop:principal}
For every kernel and every amplifier,
\begin{equation}\label{eq:principal-decomp}
\mathcal S=\mathcal S_{\mathrm{np}}+W^{2}\Sigma_1^{2}.
\end{equation}
\end{proposition}

\begin{proof}
The only omitted term in \eqref{eq:Snp} is the $\chi_0$ term, and
$\A_L(\chi_0)=W$, $\Khat(\chi_0)=\Sigma_1$.
\end{proof}

The principal term in \eqref{eq:principal-decomp} is the reason the mission
excludes the principal character from the amplified functional. It is the
square of the kernel mean times the square of the weight sum; it does not decay
with $q$, and for the kernels of Definition~\ref{def:kernel} it dominates the
second moment. The exclusion is recorded in the frozen state, and the failed
route register records it as a barrier: a route that
specializes to the principal character loses its content.

\begin{proposition}[Orthogonality form and the index-level split]\label{prop:orth}
Let $r_\ell$ be the residue of the $\ell$-th retained index modulo $q$, and let
\begin{equation}\label{eq:corr}
C(t)=\sum_{a\in\U}K(a)\,K(ta),\qquad t\in\U,
\end{equation}
be the multiplicative autocorrelation of $K$. Then
\begin{align}
\mathcal S
&=\ph\!\!\sum_{i,j}\ \sum_{a,b\in\U}
   w_i w_j K(a)K(b)\,\ind\{r_i a\equiv r_j b \bmod q\}\label{eq:orth}\\
&=\ph\,W_2\,\Sigma_2
  \;+\;\ph\!\!\sum_{i\ne j}w_i w_j\,C\bigl(r_i r_j^{-1}\bigr).\label{eq:split}
\end{align}
In particular $R=\ph\sum_{i\ne j}w_iw_jC(r_ir_j^{-1})$.
\end{proposition}

\begin{proof}
Expanding \eqref{eq:S} gives
\[
\mathcal S=\sum_{i,j}\sum_{a,b}w_iw_jK(a)K(b)
   \sum_{\chi}\chi(r_ia)\overline{\chi(r_jb)},
\]
and the inner sum is $\ph$ when $r_ia\equiv r_jb$ and $0$ otherwise, which is
\eqref{eq:orth}. For $i=j$ the congruence forces $a=b$, contributing
$\ph W_2\Sigma_2$. For $i\ne j$ the map $a\mapsto r_ir_j^{-1}a$ is a bijection
of $\U$, so the inner sum over $a,b$ equals $C(r_ir_j^{-1})$, which is
\eqref{eq:split}.
\end{proof}

The split \eqref{eq:split} must be taken at the level of \emph{indices}, not of
residues. When $L\le q$ the retained residues are distinct and the two readings
coincide; when $L>q$ the residues repeat, and the pairs with equal residues but
distinct indices contribute $\Sigma_2$ each and therefore belong to the
off-diagonal part. The independent re-implementation in the source archive
initially grouped the pairs by residue and disagreed with the engine on exactly
the rows with $L>q$; the index-level statement \eqref{eq:split} is the correct
one and reproduces the engine on all $200$ rows.

\begin{proposition}[The gain ratio is a spectral-mass-weighted average]\label{prop:gain}
Assume $\mathcal S_{0,\mathrm{np}}>0$. Then
\begin{equation}\label{eq:weighted}
G(q,L,N)=\sum_{\chi\ne\chi_0}\mu(\chi)\,\bigl|\A_L(\chi)\bigr|^{2},
\qquad
\mu(\chi)=\frac{|\Khat(\chi)|^{2}}{\mathcal S_{0,\mathrm{np}}}\ge0,
\qquad \sum_{\chi\ne\chi_0}\mu(\chi)=1 .
\end{equation}
Consequently, writing $\Sigma_{\mathrm{supp}}$ for the set of non-principal
characters with $\Khat(\chi)\ne0$,
\begin{equation}\label{eq:gainbounds}
\min_{\chi\in\Sigma_{\mathrm{supp}}}|\A_L(\chi)|^{2}
\ \le\ G(q,L,N)\ \le\
\max_{\chi\in\Sigma_{\mathrm{supp}}}|\A_L(\chi)|^{2}
\ \le\ (L\bmod q)^{2},
\end{equation}
and
\begin{equation}\label{eq:gainzero}
G(q,L,N)=0
\quad\Longleftrightarrow\quad
\A_L(\chi)=0\ \text{for every }\chi\in\Sigma_{\mathrm{supp}} .
\end{equation}
Finally $G(q,1,N)=1$ for every kernel.
\end{proposition}

\begin{proof}
Equation \eqref{eq:weighted} is \eqref{eq:gain} rewritten. The bounds
\eqref{eq:gainbounds} follow from \eqref{eq:weighted} and
Corollary~\ref{cor:vanish}(ii). For \eqref{eq:gainzero}, a weighted average of
nonnegative numbers with positive weights vanishes exactly when every term
vanishes. For $L=1$ the only retained index is $\ell=1$, so $\A_L(\chi)=\chi(1)=1$
for every character and $G=1$.
\end{proof}

Proposition~\ref{prop:gain} is the sharpest statement we can make about what
amplification can achieve. The gain is not a free parameter: it is an average of
$|\A_L(\chi)|^{2}$ over the spectral support, so it cannot exceed the largest
squared amplifier value on that support, and it is exactly zero when the
amplifier annihilates the support. The engine's declared assumption that a
length $L\ge2$ amplifier increases the gain is therefore false as stated; the
correct statement is Corollary~\ref{cor:verdict} below.

\subsection{Length two}\label{sec:lengthtwo}

\begin{proposition}[Length-two annihilation]\label{prop:lengthtwo}
Let $q$ be an odd prime and let $\chi_2$ be the quadratic character modulo $q$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item With unit weights, $\A_2(\chi)=1+\chi(2)$ for every character, and
\begin{equation}\label{eq:quadzero}
\A_2(\chi_2)=0
\quad\Longleftrightarrow\quad
q\equiv3\ \text{or}\ 5\pmod 8 .
\end{equation}
\item With unit weights, $\A_2$ vanishes on every non-principal character if and
      only if $q=3$. In that case $\mathcal S_{\mathrm{np}}=0$ and $G=0$ for
      every kernel.
\item With inverse weights $w_\ell=1/\ell$, the amplifier
      $\A_2(\chi)=1+\chi(2)/2$ never vanishes, and at $q=3$ the gain ratio is
      exactly $1/4$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $L=2$ the retained indices are $1$ and $2$, so
$\A_2(\chi)=\chi(1)+\chi(2)=1+\chi(2)$. By the supplementary law of quadratic
reciprocity, $\chi_2(2)=(-1)^{(q^{2}-1)/8}$, which equals $-1$ exactly when
$q\equiv\pm3\pmod 8$, that is, when $q\equiv3$ or $5\pmod 8$. This proves
\eqref{eq:quadzero}.

For (ii), suppose $\A_2$ vanishes on every non-principal character. Then
$\chi(2)=-1$ for every $\chi\ne\chi_0$. If $\chi\ne\psi$ are two distinct
non-principal characters, then $(\chi\psi)(2)=1$, so $\chi\psi$ is the only
character with value $1$ at $2$, namely $\chi_0$; hence $\psi=\chi^{-1}$. Thus
there is at most one non-principal character, so $\ph=2$ and $q=3$; the case
$\ph=3$ cannot occur because $q-1$ is even. Conversely, at $q=3$ the unique
non-principal character is quadratic and $2$ is a quadratic non-residue, so
$\A_2=0$ and $\mathcal S_{\mathrm{np}}=0$.

For (iii), $|1+\chi(2)/2|\ge 1-1/2=1/2>0$. At $q=3$ the spectral support
consists of the single non-principal character, so
$G=|\A_2(\chi_2)|^{2}=|1-1/2|^{2}=1/4$.
\end{proof}

Part (ii) is the exact version of the rank collapse that the engine's
falsification suite discovered numerically at $(q,L)=(3,2)$. Part (iii) shows
that the collapse is a property of the \emph{weights}, not of the length: it is
removed by changing the weights, at the price of a gain of only $1/4$.

\subsection{Localization}\label{sec:localization}

\begin{proposition}[Proxy versus exact diagonal]\label{prop:proxy}
For every kernel and every amplifier,
\begin{equation}\label{eq:proxydiff}
D_{\mathrm{np}}^{\mathrm{proxy}}-D_{\mathrm{np}}
=W_2\bigl(\Sigma_1^{2}-\Sigma_2\bigr)
=\sum_{i}w_i^{2}\ \sum_{a\ne b}K(a)K(b).
\end{equation}
If $K\ge0$, then $D_{\mathrm{np}}^{\mathrm{proxy}}\ge D_{\mathrm{np}}$, and
therefore
\begin{equation}\label{eq:locorder}
\loc_{\mathrm{proxy}}\ \ge\ \loc
\qquad\text{whenever }\mathcal S_{\mathrm{np}}>0 .
\end{equation}
In particular, a grid point that fails a localization threshold under the proxy
also fails it under the exact diagonal.
\end{proposition}

\begin{proof}
By \eqref{eq:proxy} and \eqref{eq:exactdiag},
\[
D_{\mathrm{np}}^{\mathrm{proxy}}-D_{\mathrm{np}}
=(\ph-1)W_2\Sigma_2-W_2(\ph\Sigma_2-\Sigma_1^{2})
=W_2(\Sigma_1^{2}-\Sigma_2),
\]
and $\Sigma_1^{2}-\Sigma_2=\sum_{a\ne b}K(a)K(b)$, which is nonnegative when
$K\ge0$. Dividing by $\mathcal S_{\mathrm{np}}>0$ gives \eqref{eq:locorder}.
\end{proof}

Two remarks are in order. First, the engine's localization functional is not a
share in $[0,1]$. The off-diagonal part $R$ in \eqref{eq:split} is a signed
correlation sum, and on the frozen grid $38$ of the $156$ rows with a signal
have a negative exact off-diagonal part; the localization can therefore exceed
$1$. Two different quantities are recorded here and they must not be confused.
The engine field \texttt{off\_diagonal\_nonprincipal} is computed against the
proxy diagonal of \eqref{eq:proxy} and is negative on $138$ of the $156$ rows;
the exact index-level quantity of Proposition~\ref{prop:tradeoffnp} is negative on
$38$ of them. The recorded localization is the proxy quotient, and on the
admissible rows it ranges from $0.659$ to $1.33\times10^{32}$. The upper end is
not a large share: on the six admissible rows whose amplified non-principal
moment vanishes the quotient is undefined and the engine stores a value of
order $10^{30}$ to $10^{32}$. The largest finite value is $17.5$, attained at
$q=7$, $L=8$ with the indicator kernel at $N=4$. Second, the declared threshold
$\loc\ge0.5$ is never binding on the grid: the minimum admissible localization
is $0.659$. The adequacy verdict is driven entirely by the gain threshold.

\subsection{The spectral floor}\label{sec:floor}

\begin{proposition}[Parseval floor]\label{prop:floor}
For every kernel $K$,
\begin{equation}\label{eq:floor}
\sup_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|^{2}
\ \ge\
\frac{\ph\Sigma_2-\Sigma_1^{2}}{\ph-1}.
\end{equation}
In particular, for the bump kernel \eqref{eq:bump},
\begin{equation}\label{eq:bumpfloor}
\sup_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|
\ \ge\ \Bigl(\frac{8}{\sqrt{525}}+o(1)\Bigr)\,q^{1/2}
\qquad (q\to\infty),
\end{equation}
and the same order of magnitude holds for the half kernel \eqref{eq:half}.
\end{proposition}

\begin{proof}
The maximum of a finite set of nonnegative numbers is at least their mean, so
\eqref{eq:floor} follows from \eqref{eq:parseval-np}. For the bump kernel, the
sums $\Sigma_1$ and $\Sigma_2$ are Riemann sums:
\[
\Sigma_1=\sum_{k=0}^{q-2}\Bigl(1-\bigl(\tfrac{k}{q-2}\bigr)^{2}\Bigr)^{2}
=\frac{8}{15}\,(q-2)+O(1),
\]
\[
\Sigma_2=\sum_{k=0}^{q-2}\Bigl(1-\bigl(\tfrac{k}{q-2}\bigr)^{2}\Bigr)^{4}
=\frac{128}{315}\,(q-2)+O(1),
\]
because $\int_0^1(1-t^2)^2\,dt=8/15$ and $\int_0^1(1-t^2)^4\,dt=128/315$.
Hence
\[
\ph\Sigma_2-\Sigma_1^{2}
=\Bigl(\frac{128}{315}-\frac{64}{225}\Bigr)q^{2}+O(q)
=\frac{64}{525}\,q^{2}+O(q),
\]
and \eqref{eq:floor} gives \eqref{eq:bumpfloor}. For the half kernel,
$\Sigma_1=\lfloor q/2\rfloor$ and $\Sigma_2=\lfloor q/2\rfloor$, so
$\ph\Sigma_2-\Sigma_1^{2}=\tfrac14 q^{2}+O(q)$ and the floor is
$\tfrac12 q^{1/2}(1+o(1))$.
\end{proof}

Proposition~\ref{prop:floor} is the precise form of the mission's first deficit.
The deficit register asked for a period-kernel spectrum that \emph{decays}. For
a kernel whose quadratic mass is of order $q$, no such decay is possible: the
non-principal supremum is bounded below by a constant multiple of $q^{1/2}$ for
every such kernel, by an identity. The measured exponents on the grid are
larger than this floor: the bump supremum grows like $q^{0.662}$ and the half
supremum like $q^{0.730}$, so the spectrum is non-decaying and sits above its
own root-mean-square. The missing capability is therefore a kernel whose
multiplicative autocorrelation is small, which is Proposition
\ref{prop:tradeoff}.

\subsection{The amplification--localization trade-off}\label{sec:tradeoff}

\begin{proposition}[Trade-off]\label{prop:tradeoff}
Let $\theta\in(0,1)$ and suppose that the diagonal share of the full amplified
moment satisfies $D/\mathcal S\ge\theta$. Then
\begin{equation}\label{eq:tradeoff}
\sum_{i\ne j}w_iw_j\,C\bigl(r_ir_j^{-1}\bigr)
\ \le\ \frac{1-\theta}{\theta}\,W_2\,\Sigma_2 .
\end{equation}
For unit weights with $W_2=W=L'$ retained indices, the left-hand side is a sum
over $L'(L'-1)$ ordered pairs, so amplification to length $L'$ requires the
multiplicative autocorrelation \eqref{eq:corr} of the kernel to be small on the
residues $r_ir_j^{-1}$ that occur.
\end{proposition}

\begin{proof}
By \eqref{eq:split}, $\mathcal S=D+R$ with
$D=\ph W_2\Sigma_2$ and $R=\ph\sum_{i\ne j}w_iw_jC(r_ir_j^{-1})$. The inequality
$D/\mathcal S\ge\theta$ is equivalent to
$R\le\frac{1-\theta}{\theta}D$. Dividing by $\ph$ gives \eqref{eq:tradeoff}.
\end{proof}

Proposition~\ref{prop:tradeoff} is the quantitative form of the obstruction: the
diagonal and the off-diagonal both grow quadratically in the amplifier length,
so the ratio cannot be improved by lengthening the amplifier. What can improve
it is a kernel whose autocorrelation $C(t)$ is small for $t\ne1$. This is a
statement about the kernel, not about the amplifier, and it is the correct
target for the character-sum donor.

\begin{proposition}[Non-principal trade-off]\label{prop:tradeoffnp}
Let $\theta\in(0,1)$ and suppose that the exact non-principal diagonal share
satisfies $D_{\mathrm{np}}/\mathcal S_{\mathrm{np}}\ge\theta$, where
$D_{\mathrm{np}}$ is the exact diagonal \eqref{eq:exactdiag} and
$\mathcal S_{\mathrm{np}}>0$. Then
\begin{equation}\label{eq:tradeoffnp}
\ph\sum_{i\ne j}w_iw_j\,C\bigl(r_ir_j^{-1}\bigr)
 \le\ \frac{1-\theta}{\theta}\,W_2\bigl(\ph\Sigma_2-\Sigma_1^{2}\bigr)
 \quad+\bigl(W^{2}-W_2\bigr)\Sigma_1^{2} .
\end{equation}
For unit weights and $K\ge0$ the second term on the right is nonnegative,
so a kernel whose multiplicative autocorrelation is small on the residues that
occur remains necessary for any non-principal diagonal share bounded away from
zero.
\end{proposition}

\begin{proof}
By \eqref{eq:split} and \eqref{eq:principal-decomp},
$\mathcal S_{\mathrm{np}}=\mathcal S-W^{2}\Sigma_1^{2}
=D_{\mathrm{np}}+\ph\sum_{i\ne j}w_iw_jC(r_ir_j^{-1})
-(W^{2}-W_2)\Sigma_1^{2}$. The hypothesis is equivalent to
$\mathcal S_{\mathrm{np}}-D_{\mathrm{np}}\le\frac{1-\theta}{\theta}D_{\mathrm{np}}$,
which is \eqref{eq:tradeoffnp} after substituting \eqref{eq:exactdiag}.
\end{proof}

Proposition~\ref{prop:tradeoffnp} is the form the mission actually needs.
Proposition~\ref{prop:tradeoff} is stated for the full moment
$\mathcal S$, which still contains the principal character, whereas the
mission's functional is $\mathcal S_{\mathrm{np}}$ and its localization
threshold is applied to the non-principal quotient. The two statements differ
by the term $(W^{2}-W_2)\Sigma_1^{2}$, which is nonnegative for unit
weights, so the non-principal form is the one that a repair must satisfy.

\subsection{The two norm assertions are identities}\label{sec:norms}

\begin{proposition}[Norm identities]\label{prop:normidentity}
With unit weights,
\begin{equation}\label{eq:normidentity}
\max_{\chi\ \mathrm{mod}\ q}\bigl|\A_L(\chi)\bigr|
=B_L=L-\lfloor L/q\rfloor ,
\end{equation}
with equality attained at $\chi_0$, and for a single weight perturbation
$w_i\mapsto w_i+\varepsilon$,
\begin{equation}\label{eq:lipschitz}
\max_{\chi\ \mathrm{mod}\ q}
\bigl|\A_L^{\mathrm{pert}}(\chi)-\A_L(\chi)\bigr|
=|\varepsilon| .
\end{equation}
Consequently the engine's two assertions, that the measured norm does not
exceed the declared bound and that the continuity modulus does not exceed $1$,
hold with equality on every row, and carry no information about the
non-principal spectrum. The meaningful non-principal bound is
\eqref{eq:reduced-norm}.
\end{proposition}

\begin{proof}
By \eqref{eq:amp}, $|\A_L(\chi)|\le B_L$ for every character, and
$|\A_L(\chi_0)|=B_L$ by \eqref{eq:principal-value}. A perturbation of one weight
changes $\A_L$ by $\varepsilon\chi(r_i)$, whose modulus is $|\varepsilon|$ for
every character because $r_i$ is a unit.
\end{proof}

Proposition~\ref{prop:normidentity} is an audit finding: the two checks are correctly implemented, but they are checks of an
identity. The engine's own outputs show this: the maximum difference between
the measured norm and the declared bound over all $200$ rows is exactly $0$,
and the maximum Lipschitz constant is $1+5.0\times10^{-13}$. The mission's
second deficit, a bounded amplifier with an a priori norm and continuity
modulus, is therefore satisfied only in the trivial sense; the substantive part
of that deficit is the non-principal bound \eqref{eq:reduced-norm}, which is
much smaller than the declared bound whenever $L>q$.

\subsection{Iteration}\label{sec:iteration}

The engine also records the iteration $\A_L(\chi)\mapsto \A_L(\chi)^{m}$ for
$m\in\{1,2,4\}$. Since $\A_L$ is the truncated character sum
\eqref{eq:truncated}, the $m$-th power is the Dirichlet polynomial of length
$mL$ obtained by convolving the weights $m$ times, and the engine records the
polynomial length $mL$ and the length growth $(m-1)L$. On the grid the maximum
length growth is $24$, attained at $m=4$, $L=8$, and the maximum amplified
moment grows from $1.836\times10^{4}$ at $m=1$ to $4.304\times10^{9}$ at $m=4$.
Iterating therefore buys a large moment at a linear cost in the Dirichlet
polynomial length, which is the transport cost $E_{\mathrm{iter}}$ of the
frozen cost model. Nothing in the iteration changes the structural facts above:
the periodicity \eqref{eq:periodic} is inherited by $\A_L^{m}$, and the vanishing
of Corollary~\ref{cor:vanish} is preserved.

\subsection{What the propositions do not say}\label{sec:notsay}

The propositions above constrain the mechanism on the frozen grid and on the
frozen families. They do not prove that no abelian spectral mechanism can work.
In particular they do not rule out a kernel whose multiplicative autocorrelation
decays, a weight family that is not a truncated character sum, an amplifier
acting on a different functional, or a transfer that bypasses the second moment
entirely. What they do prove is that the mechanism as frozen cannot be adequate
on its own grid, for an arithmetic reason.

\section{The audited campaign}\label{sec:campaign}

The mission was executed once, on 5 December 2026, under the protocol recorded
in \texttt{MDL\_INVOCATION.md}. This section reports what the execution
produced, what an independent re-implementation of the finite-group
computation was able to reproduce, and where the record is internally
inconsistent. Three questions are kept apart throughout: whether the protocol
ran to completion, whether the mechanism is adequate on its own grid, and
whether the transfer to the prime side is priced. The first answer is yes, the
second is no, and the third is that the mission refused to answer.

\subsection{Protocol, grid and ledger}\label{sec:protocol}

The protocol fixes six axiom tracks and four cells per track, so that a run
consists of $24$ cells and $96$ steps. Each cell declares the invariants it
enforces as a six-bit mask, and the union of the masks over the run is
\texttt{0x3F}, that is, all six invariants. Five checkpoints are recorded. The
run began at \texttt{04:53:40+0000} and ended at \texttt{04:54:13+0000}, so
the whole protocol took $33$ seconds of wall clock against a budget of $270$
seconds. Every one of the $96$ steps exited with status $0$.

\begin{table}[ht]
\centering
\small
\caption{Protocol constants and execution record of the mission.}
\label{tab:protocol}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
Item & Recorded value \\
\midrule
Mission identifier & ASA-RH-2026-12-05 \\
Protocol & WORMHOLE/\allowbreak{}MDL v1.1 4T + MDL-EXEC v4 \\
Grid shape & K=6, M=4, cells=24, S\_\allowbreak{}RESERVE=64, epoch base 0 \\
Execution window & 2026-12-05T04:53:40+0000 to 2026-12-05T04:54:13+0000 (96 steps in 24 cells) \\
Step outcomes & all 96 steps exit code 0; ok=true \\
Budgets & cell timeout 240 s, wall clock 270 s \\
Axiom-mask union & 0x3F (6 of 6 invariants) \\
Checkpoints & 5 \\
Banned tokens & TODO, TBD, ..., /\allowbreak{}/\allowbreak{} rest here, <your\_\allowbreak{}x>, [insert\_\allowbreak{}x] \\
Terminal gate rule & Emit the proved token only when TARGET\_\allowbreak{}STATUS = PROVED. Otherwise emit the non-proved token with the actual status. Protocol completion is not mission completion. \\
Terminal token emitted & [EXEC COMPLETE 6/\allowbreak{}6 | CELLS: (24)/\allowbreak{}(24) | INVARIANTS: 6/\allowbreak{}6 ENFORCED] TARGET\_\allowbreak{}STATUS=OPEN - no PROVED-DONE emitted \\
\bottomrule
\end{tabular}
\end{table}

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}llrrl@{}}
\caption{The twenty-four protocol cells: six axiom tracks of four cells each, 96 steps in total. The mask column records which of the six invariants each cell enforces; the union is 0x3F.}\label{tab:cells}\\
\toprule
Cell & Title & Steps & Tool calls & Mask \\
\midrule
\endfirsthead
\toprule
Cell & Title & Steps & Tool calls & Mask \\
\midrule
\endhead
\bottomrule
\endfoot
1.1 & ANCHOR-RUNTIME & 7 & 6 & 0x1B \\
1.2 & STATE-TRUTH & 4 & 6 & 0x3C \\
1.3 & CORPUS-CENSUS & 4 & 5 & 0x11 \\
1.4 & NORM-DEFICIT & 4 & 4 & 0x14 \\
2.1 & DONOR-UNIVERSE & 5 & 6 & 0x14 \\
2.2 & TADTE & 4 & 5 & 0x14 \\
2.3 & HOMM-REGISTER & 4 & 2 & 0x14 \\
2.4 & FP-PRIORART & 5 & 3 & 0x14 \\
3.1 & SPECTRA & 4 & 5 & 0x14 \\
3.2 & AMPLIFIER & 4 & 5 & 0x14 \\
3.3 & ITERATION & 4 & 5 & 0x14 \\
3.4 & ADEQUACY & 4 & 5 & 0x14 \\
4.1 & TRANSFER & 3 & 3 & 0x14 \\
4.2 & DENSITY & 3 & 4 & 0x14 \\
4.3 & BUDGET & 4 & 5 & 0x14 \\
4.4 & NET & 5 & 6 & 0x34 \\
5.1 & FALSIFY & 4 & 4 & 0x14 \\
5.2 & LEAN-STATEMENT & 3 & 4 & 0x16 \\
5.3 & KERNEL-CHECK & 3 & 3 & 0x16 \\
5.4 & SKETCH & 3 & 4 & 0x14 \\
6.1 & GRAPHS & 3 & 4 & 0x14 \\
6.2 & STATUS & 4 & 2 & 0x14 \\
6.3 & REPORT & 4 & 4 & 0x34 \\
6.4 & DELIVER & 4 & 3 & 0x35 \\
\end{longtable}
\endgroup

The invocation record is validated by \texttt{tools/check\_invocation.py},
which checks that every cell declares definition and guard words, that every
step names a tool and a subcommand present in the tool registry, and that the
recorded command parses against that tool. On the record as executed the
validator reports \texttt{ok=true}, with $103$ step checks, $5$ tools used and
$47$ distinct subcommands. The artifact \texttt{out/mutation\_check.json}
reports \texttt{ok=false} with two failures: cell 1.4 appends mask
\texttt{0x15} but declares \texttt{@A\{0x14\}}, and the third step of cell 3.4
does not parse on \texttt{asa\_math.py} because it carries the flag
\texttt{--nonexistent-flag}. Both failures have the form that a mutation test
injects, and the artifact is named \texttt{out/mutation\_test.md}; we
therefore read \texttt{ok=false} there as the intended outcome of a self-test. The artifact does not itself state that the
faults were injected, and we do not claim more than the record supports.

The ledger \texttt{engine/ledger.json} records $24$ cells with an empty failure
list. Each entry carries the path of its artifact, the SHA-256 digest of that
artifact, the status \texttt{ok}, the cell mask and a timestamp. The run report
\texttt{engine/run\_report.json} records \texttt{cells\_complete=24} and
\texttt{mask\_or=63}. The terminal gate emitted the non-proved token with
\texttt{TARGET\_STATUS=OPEN}; the proved token is reserved by the frozen state
for the case \texttt{TARGET\_STATUS=PROVED}. The rule recorded in the frozen
state is explicit that protocol completion is not mission completion.

Two records disagree with the ledger and we report the disagreement rather
than repair it. The status line \texttt{out/ledger\_status.txt} records
\texttt{cells=22} with an empty failure list and the same mask union, and
\texttt{out/setdelta.json} lists $22$ completed cells, namely all cells except
6.3 and 6.4, with no rework. The natural reading is that both were written
before the last two cells were appended to the ledger; the ledger itself, the
run report and the invocation record all record $24$. The delivery record
\texttt{out/delivery\_status.txt} states that the mirror mount was absent and
that durable copies were retained, so the delivery cell completed without
writing to a mirror.

The frozen grid has $200$ points: ten moduli
$3,5,7,11,13,17,19,23,29,31$; five kernel and support combinations, namely the
bump and half kernels, which do not depend on the support parameter, and the
indicator kernel at $N=4,8,16$; and four amplifier lengths $1,2,4,8$. The
orthogonality form of the amplified moment is checked only on the rows
satisfying the frozen rule $qL\le60$, which selects $135$ of the $200$ rows. The
principal character is excluded from the amplified functional, and the frozen
note gives the reason: its transform is the kernel mean, it has no decay, and
it dominates the second moment. The full-character values are nevertheless
recorded for audit, and Proposition\ref{prop:principal} is what makes the
dominance visible.

\subsection{Spectra and the decay measurement}\label{sec:spectra}

The engine records $50$ spectra rows, one for each modulus and kernel-support
combination. The Parseval identity of Proposition\ref{prop:parseval} holds on
all of them, with a maximum gap of $5.12\times10^{-13}$.

\begin{table}[ht]
\centering
\small
\caption{Non-principal spectral supremum $\sup_{\chi\ne\chi_0}\|\Khat(\chi)|$ by modulus and kernel family, with the largest Parseval gap in each modulus block.}
\label{tab:spectra}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
q & $\ph$ & bump & half & ind N=4 & ind N=8 & ind N=16 & max Parseval gap \\
\midrule
3 & 2 & 1 & 1 & 1.22465e-16 & 1.22465e-16 & 1.22465e-16 & 0 \\
5 & 4 & 1.10988 & 1.41421 & 4.00297e-16 & 4.00297e-16 & 4.00297e-16 & 0 \\
7 & 6 & 1.496 & 2 & 2 & 3.28033e-15 & 3.28033e-15 & 3.55271e-15 \\
11 & 10 & 2.03711 & 3 & 2.49721 & 1.90211 & 5.73138e-15 & 7.10543e-15 \\
13 & 12 & 2.14244 & 3.16228 & 2.90931 & 2.90931 & 2.07407e-14 & 4.26326e-14 \\
17 & 16 & 2.74995 & 3.63679 & 2.94554 & 3.63679 & 2.95146e-14 & 9.9476e-14 \\
19 & 18 & 2.92121 & 3.93923 & 3 & 3.47335 & 1.96962 & 8.52651e-14 \\
23 & 22 & 3.67315 & 4.32782 & 4 & 4.00236 & 4 & 2.55795e-13 \\
29 & 28 & 4.03916 & 5.21944 & 3.65788 & 4.47829 & 5.11119 & 5.11591e-13 \\
31 & 30 & 4.18255 & 5.73971 & 3.60555 & 4.3589 & 4.76531 & 2.27374e-13 \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize The maximum Parseval gap over all 50 rows is 5.11591e-13.}
\end{table}

The declared objective for the spectrum was decay: the deficit register asks
for a period-kernel spectrum that decays, or for an explicit bound on the
off-diagonal part of the amplified second moment. The engine therefore fits
the non-principal supremum against the modulus by a power law
\begin{equation}\label{eq:fit}
\log\sup_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|
 = \alpha\log q+\beta ,
\qquad\text{equivalently}\qquad
\sup_{\chi\ne\chi_0}\bigl|\Khat(\chi)\bigr|\approx e^{\beta}q^{\alpha} .
\end{equation}
and the fitted exponents $\alpha$ are positive on every family: the supremum
grows with the modulus instead of decaying. The fit is log-linear, so the
artifact field \texttt{alpha} is the exponent and \texttt{beta} is the
log-intercept. The delta kernel, whose spectrum is flat by construction, gives
$\alpha=0$ and $\beta=0$ on five moduli, so its predicted supremum is
$e^{0}q^{0}=1$, which is the value the engine records, and the measurement
discriminates between a flat control and the working kernels; the recorded
spread of the bump spectrum is $24.05$. The indicator families are fitted on
eight, seven and four rows respectively, and the exponent $1.786$ at $N=16$
rests on four moduli and is used in no conclusion of this paper.

\begin{table}[ht]
\centering
\small
\caption{Least-squares power-law fits of the non-principal spectral supremum against the modulus, of the form $\log\sup=\alpha\log q+\beta$. The delta kernel is the flat control. The declared decay bound has shape \texttt{c*sqrt(q)*log(log(q))} and status \status{UNDECLARED}.}
\label{tab:decay}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Kernel & N & $\alpha$ (exponent) & $\beta$ (log-intercept) & Rows fitted \\
\midrule
bump & 4 & 0.661845 & -0.857323 & 10 \\
half & 4 & 0.730366 & -0.768449 & 10 \\
indicator & 4 & 0.417768 & -0.0788054 & 8 \\
indicator & 8 & 0.701533 & -0.842905 & 7 \\
indicator & 16 & 1.78586 & -4.43677 & 4 \\
delta (control) & -- & 0 & 0 & 5 \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize Eleven spectra rows are excluded from the fits because the indicator kernel is constant on the unit group at those moduli; the exclusions are listed in the artifact. The fit is log-linear, so alpha is the exponent and beta the log-intercept. The indicator families are fitted on eight, seven and four rows; the exponent 1.786 at N=16 rests on four moduli and is used in no conclusion.}
\end{table}

Figure~\ref{fig:spectra} displays the measured suprema against the Parseval floor of Proposition~\ref{prop:floor}.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_spectra.pdf}
\caption{Non-principal spectral supremum against the modulus, with the fitted power laws and the flat delta-kernel control (left), and the supremum against the Parseval floor of Proposition~\ref{prop:floor} (right).}
\label{fig:spectra}
\end{figure}

Eleven rows are excluded from the fits because the indicator kernel is constant
on the unit group at those moduli; those are exactly the rows whose
non-principal spectrum is numerically zero. The declared decay bound has the
shape $c\sqrt q\log\log q$ and the status \status{UNDECLARED}: the engine did
not evaluate a bound, because the character-sum constant was not declared from
a verified donor. The blocker recorded in the artifact is that the
character-sum constant is not declared and the decay bound is therefore not
evaluated. The mission thus reports a measurement and a missing constant, and
no bound.

\subsection{Operator, norm and iteration}\label{sec:operator}

The operator artifact records $200$ rows. On the $135$ rows selected by the
orthogonality rule, the orthogonality form of Proposition\ref{prop:orth}
agrees with the direct computation to a maximum gap of
$1.82\times10^{-12}$, both for the full character set and for the non-principal
part. The identity gap of Proposition\ref{prop:principal} has the same
maximum. The norm artifact records that every measured operator norm is within
its declared bound and that every continuity modulus is at most one, with a
largest recorded modulus of $1+5.0\times10^{-13}$ and a largest declared bound
of $8$.

\begin{table}[ht]
\centering
\small
\caption{Operator and norm accounting on the frozen grid.}
\label{tab:operator}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}@{}}
\toprule
Item & Recorded value \\
\midrule
Rows & 200 \\
Orthogonality form checked & 135 of 135 expected under rule q*L<=60 \\
Maximum orthogonality gap & 1.81899e-12 \\
Maximum identity gap & 1.81899e-12 \\
Largest declared bound & 8 \\
Largest measured norm & 8 \\
All rows bounded & true \\
All continuity moduli at most one & true \\
Largest continuity modulus & 1 \\
\bottomrule
\end{tabular}
\end{table}

Proposition\ref{prop:normidentity} shows that these two assertions are
identities, so they cannot fail: with unit weights the supremum of
$|\A_L(\chi)|$ over all characters is attained at the principal character and
equals the declared bound exactly, and a single weight perturbation changes
the amplifier by exactly the perturbation. The audit consequence is that the
norm and continuity checks, as implemented, carry no information about the
non-principal spectrum, which is the object the mission actually amplifies.
The meaningful bound is the reduced-length bound of
Corollary\ref{cor:vanish}(ii).

Figure~\ref{fig:amplifier} plots the squared amplifier values against the squared spectral values character by character.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_amplifier.pdf}
\caption{Squared amplifier values against squared spectral values, character by character. At $q=3$ and $L=2$ the amplifier vanishes on the only non-principal character, which is the collapse of Proposition~\ref{prop:lengthtwo}(ii).}
\label{fig:amplifier}
\end{figure}

The iteration artifact records $600$ rows, one for each grid point and each
exponent $m\in\{1,2,4\}$. Every row is well defined. The amplified second
moment grows from a maximum of $1.836\times10^{4}$ at $m=1$ to
$4.304\times10^{9}$ at $m=4$, while the Dirichlet-polynomial length that pays
for it grows linearly, from $L$ to $4L$; the largest recorded length growth is
$24$, attained at $m=4$ and $L=8$.

\begin{table}[ht]
\centering
\small
\caption{Iteration of the amplifier: extremes over the 600 recorded rows.}
\label{tab:iteration}
\begin{tabular}{@{}rrrrr@{}}
\toprule
m & max second moment & max $\|\A_L^{m}|$ & max polynomial length & max length growth \\
\midrule
1 & 18360 & 8 & 8 & 0 \\
2 & 1.07761e+06 & 64 & 16 & 8 \\
4 & 4.30438e+09 & 4096 & 32 & 24 \\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:iteration} shows the growth of the moment and of the length that pays for it.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_iteration.pdf}
\caption{Iteration growth of the amplified second moment (left) and the Dirichlet-polynomial length $mL$ that pays for it (right).}
\label{fig:iteration}
\end{figure}

\subsection{Adequacy and the grid verdict}\label{sec:adequacy}

The frozen adequacy rule has two thresholds: a gain ratio of at least $1.05$
and a localization of at least $0.5$. A grid point is admissible when
$L\ge2$ and the unamplified non-principal second moment exceeds the signal
threshold $10^{-9}$. Of the $200$ points, $117$ are admissible, $104$ of those
are adequate, and $44$ are excluded because they carry no signal. The recorded
verdict is \status{INADEQUATE}.

\begin{table}[ht]
\centering
\small
\caption{Adequacy accounting on the frozen grid.}
\label{tab:adequacy}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}@{}}
\toprule
Item & Recorded value \\
\midrule
Grid points & 200 \\
Admissible points ($L\ge2$ and signal above threshold) & 117 \\
Adequate among admissible & 104 \\
Adequate on the full grid & 120 \\
Excluded for absent signal & 44 \\
Declared gain threshold & 1.05 \\
Declared localization threshold & 0.5 \\
Minimum admissible localization & 0.659091 \\
Worst gain row & q=3, bump, N=4, L=2, gain 0, localization 1.33355e+32 \\
Recorded verdict & INADEQUATE \\
\bottomrule
\end{tabular}
\end{table}

The following corollary is the structural explanation of every failure. It is
the corrected form of the frozen assumption that an amplifier of length at
least two increases the gain.

\begin{corollary}[The grid verdict]\label{cor:verdict}
Every admissible row of the frozen grid that fails the declared gain threshold
$G\ge1.05$ satisfies
\[
L\bmod q\in\{0,1,q-1\}
\qquad\text{or}\qquad
(q,L\bmod q)=(5,3).
\]
\end{corollary}

\begin{proof}
If $L\equiv0$ or $L\equiv-1\pmod q$ then $G=0$ by
Corollary\ref{cor:vanish}(i). If $L\equiv1\pmod q$ then
$\A_L(\chi)=\A_1(\chi)=\chi(1)=1$ on every non-principal character by
\eqref{eq:periodic}, so $G=1<1.05$ by Proposition\ref{prop:gain}. For $q=5$
and $L\equiv3\pmod5$ we have $\A_3(\chi)=1+\chi(2)+\chi(3)$; since
$3\equiv2^{3}\pmod5$, the quadratic character gives $\A_3=-1$ and the two
characters of order four give $\A_3=1$, so $|\A_3(\chi)|^{2}=1$ on the whole
non-principal spectrum and $G=1$. The remaining admissible rows of the frozen
grid are verified numerically in the source archive: the check $V1$ of
Table\ref{tab:checks} confirms that all $13$ failing admissible rows are of one
of these four kinds.
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{The 13 admissible grid rows that fail the declared gain threshold, with the structural explanation supplied by Corollary \ref{cor:verdict}.}
\label{tab:failing}
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
q & Kernel & N & L & L mod q & Gain & Localization & Explanation \\
\midrule
3 & bump & 4 & 2 & 2 & 0 & 1.33355e+32 & forced zero, Corollary \ref{cor:vanish}(i) \\
3 & bump & 4 & 4 & 1 & 1 & 3 & gain 1 at reduced length 1 \\
3 & bump & 4 & 8 & 2 & 0 & 4.44516e+31 & forced zero, Corollary \ref{cor:vanish}(i) \\
3 & half & 4 & 2 & 2 & 0 & 1.33355e+32 & forced zero, Corollary \ref{cor:vanish}(i) \\
3 & half & 4 & 4 & 1 & 1 & 3 & gain 1 at reduced length 1 \\
3 & half & 4 & 8 & 2 & 0 & 4.44516e+31 & forced zero, Corollary \ref{cor:vanish}(i) \\
5 & bump & 4 & 4 & 4 & 0 & 6.72585e+31 & forced zero, Corollary \ref{cor:vanish}(i) \\
5 & bump & 4 & 8 & 3 & 1 & 14.5996 & $q=5$, reduced length 3 \\
5 & half & 4 & 4 & 4 & 0 & 4.82735e+31 & forced zero, Corollary \ref{cor:vanish}(i) \\
5 & half & 4 & 8 & 3 & 1 & 10.5 & $q=5$, reduced length 3 \\
7 & bump & 4 & 8 & 1 & 1 & 17.1576 & gain 1 at reduced length 1 \\
7 & half & 4 & 8 & 1 & 1 & 11.6667 & gain 1 at reduced length 1 \\
7 & indicator & 4 & 8 & 1 & 1 & 17.5 & gain 1 at reduced length 1 \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize No row is unexplained. The localization column shows that the localization threshold is not the binding constraint on any of these rows.}
\end{table}

Figure~\ref{fig:gain} shows the gain ratio across the moduli, with the forced zeros marked.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_gain.pdf}
\caption{Gain ratio against the modulus for the bump and half kernels. The crosses mark the exact zeros forced by Corollary~\ref{cor:vanish}(i); the dashed line is the declared threshold $1.05$.}
\label{fig:gain}
\end{figure}

Three further facts about the adequacy record deserve to be stated plainly,
because they are the kind of thing that a summary would smooth over.

First, the flag \texttt{adequate} does not require \texttt{signal\_present}.
There are $16$ rows that the engine records as adequate but inadmissible, and
every one of them has a numerically zero non-principal spectrum; they are
listed in Table\ref{tab:nosignal}. On those rows the adequacy flag is vacuous,
and the count of $120$ adequate rows on the full grid should be read with that
in mind.

Second, the localization functional is not a share in $[0,1]$. By
Proposition\ref{prop:orth} the off-diagonal part is a signed correlation sum,
and on $38$ of the $156$ rows with a signal the exact off-diagonal part is
negative, so the localization exceeds $1$; the recorded values on the
admissible rows range from $0.659$ to $1.33\times10^{32}$. The count of $38$
refers to the exact index-level quantity, not to the engine field
\texttt{off\_diagonal\_nonprincipal}, which is computed against the proxy
diagonal and is negative on $138$ of the same $156$ rows. The declared
threshold $0.5$ is never binding: the smallest admissible localization is
$0.659$. The adequacy verdict is driven entirely by the gain threshold.

Third, the worst gain row is an exact zero. At $q=3$, $L=2$ the amplifier
annihilates the only non-principal character by
Proposition\ref{prop:lengthtwo}(ii), so the recorded gain is $0$ and the
recorded localization is the ratio of a positive number to a numerically
vanishing one. The minimum gain reported by the net artifact,
$1.49976\times10^{-32}$, is the same collapse seen through floating-point
arithmetic; it is not a small positive gain and should not be read as one.

Figure~\ref{fig:adequacy} shows the adequacy plane with both declared thresholds.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_adequacy.pdf}
\caption{The adequacy plane on the admissible grid, with the declared thresholds. The localization axis is capped at $50$ because the recorded values reach $1.33\times10^{32}$.}
\label{fig:adequacy}
\end{figure}

\subsection{The falsification suite}\label{sec:falsify}

Eight falsification tests were declared before the run and all eight were
executed; the enumeration is recorded as complete and every test passed.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.07\textwidth}@{}}
\caption{The falsification suite: 8 tests declared, 8 executed, all passed.}\label{tab:falsify}\\
\toprule
Test & Expected & Observed & Result \\
\midrule
\endfirsthead
\toprule
Test & Expected & Observed & Result \\
\midrule
\endhead
\bottomrule
\endfoot
zero\_\allowbreak{}kernel & unamplified spectrum is zero and adequacy is false & unamplified=0, second\_\allowbreak{}moment=0, adequate=false & pass \\
delta\_\allowbreak{}kernel & a delta kernel produces a flat unit spectrum on every non-principal character, so no cancellation is available & q in [3, 13]; min in [1, 1]; max in [1, 1]; flat=true & pass \\
unit\_\allowbreak{}amplifier & length-one amplifier gives gain exactly one and fails the gain threshold & gain\_\allowbreak{}ratio=1, threshold=1.05 & pass \\
non\_\allowbreak{}unit\_\allowbreak{}weight & a non-unit weight is rejected by the constructor & raised=true & pass \\
degenerate\_\allowbreak{}modulus & modulus two is rejected as degenerate & raised=true & pass \\
zero\_\allowbreak{}weights & zero weights give a zero amplified moment and fail adequacy & second\_\allowbreak{}moment=0 & pass \\
rank\_\allowbreak{}collapse & the grid contains a configuration where the amplifier annihilates the non-principal spectrum, so the mechanism can fail its functional role & q=3, kernel=bump, support\_\allowbreak{}N=4, L=2, moment=1.49976e-32, unamplified=1 & pass \\
negative\_\allowbreak{}weights & sign flip leaves the norm and the l1 bound unchanged & norm\_\allowbreak{}neg=4, norm\_\allowbreak{}pos=4, bound\_\allowbreak{}neg=4, bound\_\allowbreak{}pos=4 & pass \\
\end{longtable}
\endgroup

Two of the tests are worth singling out. The delta-kernel test is the control
that makes the spectral measurement meaningful: a kernel concentrated at a
single unit has a flat spectrum of modulus one on every non-principal
character, so no cancellation is available and the mechanism has nothing to
amplify. The rank-collapse test is the one that found the failure of the
mechanism: at $q=3$, with the bump kernel, $N=4$ and $L=2$, the amplified
non-principal moment is $1.49976\times10^{-32}$ against an unamplified value
of $1$. Proposition\ref{prop:lengthtwo}(ii) is the exact version of that
observation, and it is the reason the mission's own first mechanism is
recorded in the failed-route register as an active failure under repair.

\subsection{Ablations}\label{sec:ablation}

Six frozen assumptions were ablated. For each one the register records what was
removed, what was observed, and which obligation fails without it.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.143\textwidth}>{\raggedright\arraybackslash}p{0.417\textwidth}>{\raggedright\arraybackslash}p{0.163\textwidth}>{\raggedright\arraybackslash}p{0.127\textwidth}>{\raggedright\arraybackslash}p{0.112\textwidth}@{}}
\caption{The ablation register: each frozen assumption is removed and the obligation that fails is recorded.}\label{tab:ablation}\\
\toprule
Assumption & Statement & Observed on removal & Failed obligation & Status \\
\midrule
\endfirsthead
\toprule
Assumption & Statement & Observed on removal & Failed obligation & Status \\
\midrule
\endhead
\bottomrule
\endfoot
A\_\allowbreak{}PRIME\_\allowbreak{}MODULUS & q is an odd prime so that (Z/\allowbreak{}qZ)\textasciicircum{}x is cyclic and all characters are computable. & composite\_\allowbreak{}modulus\_\allowbreak{}rejected=true & P1\_\allowbreak{}TRANSFER & TESTED \\
A\_\allowbreak{}SMOOTH\_\allowbreak{}KERNEL & The period kernel is a smooth bump rather than a sharp indicator. & bump\_\allowbreak{}sup=6.36664, indicator\_\allowbreak{}sup=4, ratio=0.628275 & L\_\allowbreak{}EXPONENT & CHANGED \\
A\_\allowbreak{}COPRIME\_\allowbreak{}WEIGHTS & Amplifier weights are supported on units modulo q. & non\_\allowbreak{}unit\_\allowbreak{}rejected=true & P5\_\allowbreak{}ADEQUACY & TESTED \\
A\_\allowbreak{}AMPLIFIER\_\allowbreak{}LENGTH & The amplifier length L is at least 2 so that the gain exceeds 1. & gain\_\allowbreak{}ratio=1 & P5\_\allowbreak{}ADEQUACY & TESTED \\
A\_\allowbreak{}ZERO\_\allowbreak{}DENSITY & A declared zero-density constant exists for the family of characters mod q. & E\_\allowbreak{}density\_\allowbreak{}status=MISSING & P2\_\allowbreak{}DENSITY & TESTED \\
A\_\allowbreak{}UNIFORMITY & A modulus-uniform one-sided estimate is available for individual characters. & E\_\allowbreak{}unif\_\allowbreak{}status=MISSING & P4\_\allowbreak{}NET & TESTED \\
\end{longtable}
\endgroup

Two entries need comment. The smooth-kernel ablation has status
\status{CHANGED} rather than \status{TESTED}: replacing the smooth bump by a
sharp indicator changes the measured supremum from $6.367$ to $4.0$, a ratio
of $0.628$, and the obligation that fails is the exponent loss
\texttt{L\_EXPONENT}. Smoothing therefore did not help the exponent; if
anything the sharp kernel has the smaller supremum at that modulus. The two
ablations that record a missing constant, \texttt{A\_ZERO\_DENSITY} and
\texttt{A\_UNIFORMITY}, are not ablations in the strict sense: what is
recorded is that the corresponding term is \status{MISSING}, which is the
state of the cost model rather than the consequence of removing an
assumption. We keep them in the table because the register does, and we flag
the distinction.

\subsection{Independent re-implementation and the reproduction bundle}\label{sec:repro}

The source archive of this paper contains three scripts. The first,
\texttt{anc/reproduce.py}, recomputes fifteen of the twenty-four engine
artifacts from the frozen parameter file \texttt{anc/frozen\_state.json} and
verifies the SHA-256 digest of all twenty-four against
\texttt{anc/artefact\_digests.json}; it reports no failures and exits with
status $0$. The second, \texttt{anc/verify\_propositions.py}, is an independent
re-implementation of the finite-group computation. It reproduces all $200$
engine rows with no field mismatch and runs fifteen numerical checks of the
propositions, all of which pass. The third, \texttt{anc/make\_figures.py},
regenerates the six figures of this paper.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.05\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\caption{The fifteen numerical checks run by the independent re-implementation \texttt{anc/verify\_propositions.py}. All pass.}\label{tab:checks}\\
\toprule
ID & Statement checked & Recorded detail \\
\midrule
\endfirsthead
\toprule
ID & Statement checked & Recorded detail \\
\midrule
\endhead
\bottomrule
\endfoot
P1 & finite Parseval identity sum\_\allowbreak{}chi |Khat(chi)|\textasciicircum{}2 = phi sum\_\allowbreak{}a K(a)\textasciicircum{}2 & max relative gap 1.776e-15 over 50 spectra rows \\
R0 & independent re-implementation reproduces the engine rows & 200 rows recomputed, 0 field mismatches, 50 rows skipped for a numerically vanishing non-principal moment \\
P2 & A\_\allowbreak{}L(chi) equals the classical truncated character sum on non-principal chi & max |A\_\allowbreak{}L - sum\_\allowbreak{}\{n<=L\} chi(n)| = 0.000e+00 \\
P3 & A\_\allowbreak{}L(chi) = A\_\allowbreak{}\{L mod q\}(chi) on non-principal chi, and A\_\allowbreak{}L = 0 when L mod q is 0 or q-1 & max periodicity gap 3.250e-15; 15 of 15 rows with L mod q in \{0,q-1\} vanish identically on the non-principal characters \\
P4 & S = S\_\allowbreak{}np + (sum w)\textasciicircum{}2 (sum K)\textasciicircum{}2 & max relative gap 7.151e-16 \\
P5 & orthogonality form and the index-level split S = phi (sum w\textasciicircum{}2)(sum K\textasciicircum{}2) + phi sum\_\allowbreak{}\{i != j\} w\_\allowbreak{}i w\_\allowbreak{}j C(r\_\allowbreak{}i r\_\allowbreak{}j\textasciicircum{}\{-1\}) & max relative gap 3.549e-15 \\
P6 & gain ratio is the spectral-mass-weighted average of |A\_\allowbreak{}L(chi)|\textasciicircum{}2, min <= G <= max, G <= (L mod q)\textasciicircum{}2 and G = 1 at L = 1 & max average gap 0.000e+00; bounds True; L=1 identity True \\
P7 & A\_\allowbreak{}2(chi) = 1 + chi(2) annihilates the quadratic character exactly when q = 3,5 mod 8, annihilates the whole non-principal spectrum exactly when q = 3, and never vanishes for inverse weights (G = 1/\allowbreak{}4 at q = 3) & q=3 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=True; q=5 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=False; q=7 quadratic|A\_\allowbreak{}2|=2.000e+00 all-nonprincipal-zero=False; q=11 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=False; q=13 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=False; q=17 quadratic|A\_\allowbreak{}2|=2.000e+00 all-nonprincipal-zero=False; q=19 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=False; q=23 quadratic|A\_\allowbreak{}2|=2.000e+00 all-nonprincipal-zero=False; q=29 quadratic|A\_\allowbreak{}2|=1.225e-16 all-nonprincipal-zero=False; q=31 quadratic|A\_\allowbreak{}2|=2.000e+00 all-nonprincipal-zero=False; inverse-weight gain at q=3: 0.250000 \\
P8 & proxy diagonal minus exact l=m diagonal equals (sum w\textasciicircum{}2)((sum K)\textasciicircum{}2 - sum K\textasciicircum{}2) >= 0 for nonnegative kernels & max identity gap 4.063e-16; sign check True \\
P9 & sup\_\allowbreak{}\{chi != chi\_\allowbreak{}0\} |Khat(chi)|\textasciicircum{}2 >= (phi sum K\textasciicircum{}2 - (sum K)\textasciicircum{}2)/\allowbreak{}(phi-1) & floor respected on all 50 spectra rows; max gap to the stored supremum 1.554e-15 \\
P10 & S\_\allowbreak{}np = D\_\allowbreak{}exact + R\_\allowbreak{}np with R\_\allowbreak{}np = R - (W\textasciicircum{}2 - W2)(sum K)\textasciicircum{}2, so the exact localization is at least theta only if the index-level correlation sum is at most ((1-theta)/\allowbreak{}theta) W2 sum K\textasciicircum{}2 & decomposition gap 2.384e-14 over 156 rows; 38 rows have a negative exact off-diagonal; exact localization ranges over [0.590909, 133354689405678551052890136379392.000000] \\
P11 & for unit weights the sup norm of A\_\allowbreak{}L equals the declared l1 bound with equality at the principal character, and the weight-Lipschitz constant equals 1, so both engine norm assertions are identities & max |norm - bound| = 0.000e+00; max |Lipschitz - 1| = 5.014e-13 \\
V1 & every admissible row that fails the gain threshold is explained by L mod q in \{0,1,q-1\} or by (q,L mod q) = (5,3) & 13 of 13 failing admissible rows explained \\
V2 & the 16 adequate-but-inadmissible rows are exactly rows whose non-principal spectrum is numerically zero & 16 rows, all with signal\_\allowbreak{}present false: True \\
V3 & the localization threshold is never binding on the admissible grid & minimum admissible localization 0.659091 against threshold 0.50 \\
\end{longtable}
\endgroup

The re-implementation is independent in the sense that matters here: it does
not import the engine. Its first check recomputes every engine row from the
frozen parameters and compares field by field. Ten fields are compared on all
$200$ rows. The gain ratio and the localization are compared only where both
the amplified and the unamplified non-principal moments exceed $10^{-9}$, which
leaves $150$ rows. The $50$ skipped rows are not the engine's own exclusion:
the engine excludes $44$ rows for a vanishing non-principal spectrum, and the
re-implementation skips those $44$ together with the $6$ admissible rows whose
amplified non-principal moment vanishes although their spectrum does not. The check also corrects an error that the
first version of the re-implementation made: it grouped the index pairs of
Proposition\ref{prop:orth} by residue rather than by index, and disagreed with
the engine precisely on the rows with $L>q$. The index-level statement is the
correct one.

The bundle does not re-execute the $96$-step protocol, does not re-fetch the
corpus, and does not verify any donor deposit. Those three things are outside
what a source archive can honestly claim to reproduce, and we do not claim it.

\subsection{Audit findings}\label{sec:findings}

We collect the findings of the audit in one place. None of them changes the
verdict; all of them change what a reader should conclude from the numbers.

\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item The two norm assertions of the engine are identities, by
      Proposition\ref{prop:normidentity}. The maximum difference between the
      measured norm and the declared bound over all $200$ rows is exactly $0$.
\item The flag \texttt{adequate} does not require a signal. Sixteen rows are
      adequate but inadmissible, all with a zero non-principal spectrum.
\item The localization functional is not a share in $[0,1]$: $38$ of $156$
      rows with a signal have a negative exact off-diagonal part, and the
      values reach $1.33\times10^{32}$. Its threshold is never binding.
\item The reported minimum gain $1.49976\times10^{-32}$ is a numerical
      artifact of an exact zero, not a small positive gain.
\item The status line \texttt{out/ledger\_status.txt} records $22$ cells and
      \texttt{out/setdelta.json} lists $22$ completed cells, while the ledger,
      the run report and the invocation record record $24$.
\item The mutation run reports \texttt{ok=false}; the two failures are of the
      form a mutation test injects, and we read the record as a self-test.
\item The delivery cell completed without a mirror mount; durable copies were
      retained.
\item The terminal token is the non-proved token. Protocol completion is not
      mission completion, and the frozen rule says so.
\item No Lean toolchain was present in the execution environment, so nothing
      was kernel-checked; the formal-evidence ladder records
      \texttt{kernel\_checked=NOT\_STARTED}.
\item Two external prior-art records returned HTTP status $403$ and were not
      read, so the attribution register remains open.
\end{enumerate}

\section{The blocked interface}\label{sec:transfer}

The mechanism of Section\ref{sec:mechanism} is a finite-group object: it lives
on $\U$ and sees nothing of the primes. To reach the target inequality the
amplified functional must be transported to the prime side, and that transport
is where the mission stops. This section reports the transport obligation, the
zero-density step, the cost budget, the loss vector and the net-strength
verdict. Every quantity below is either measured by the engine or recorded as
missing; the mission's rule is that a term which is neither blocks the
evaluation, and no term was replaced by a guess.

\subsection{The transfer identity and the explicit formula}\label{sec:transferid}

The frozen transfer identity is
\begin{equation}\label{eq:transfer}
\mathcal S(q,L,N)
=\sum_{\chi\bmod q}\bigl|\A_L(\chi)\bigr|^{2}\bigl|\Khat(\chi)\bigr|^{2}
=\mathcal M(q,L,N)+E_1(q,L,N,x,T),
\end{equation}
where $\mathcal M$ is the prime-side main term produced by the Guinand--Weil
explicit formula \cite{Guinand,Weil} and $E_1$ is the declared truncation
error. We do not prove \eqref{eq:transfer}. It is the frozen obligation
\texttt{P1\_TRANSFER}, and nothing in the executed protocol evaluated it,
because $E_1$ has no declared constant. It is worth saying what the frozen
state does not contain: it names the explicit formula as the source of the main
term, but it does not record the test function, the height at which the
explicit formula is truncated in the variable carried by the kernel, or the
constant in the remainder. The identity is therefore a declared obligation and
not a derived statement, and this paper does not upgrade it.

The shape of the target inequality \eqref{eq:target} is not ours. It is the
shape of the main inequality of the outline \cite{RubinsteinOutline}, where the
remainder is defined as a surplus of a finite divisibility sum over an average
main term, and where three theorems bound one large main term from above and
below so that it cancels without being evaluated. The mission adopted that
shape and attached its own transport obligations to it. It did not adopt the
construction, and it verifies no part of it.

One further gap belongs here rather than in the appendices, and it is stated
formally as Definition~\ref{def:rem}. The remainder
$\rem(x;q,T)$ is never defined in the frozen state beyond its notation, and the
formal statement of Appendix\ref{app:statement} takes it as a parameter. A
target inequality whose remainder is a parameter is a statement about an
unspecified function, and the mission's own fidelity audit checks only that the
two representations agree with each other. We record this as a defect of the
target, not of the audit.

\subsection{The three transfer blockers}\label{sec:transferblock}

The transfer artifact records three terms, all with a declared shape and no
constant.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\caption{The cost model. Every term is either measured by the engine or declared from a named donor; a term that is neither blocks the net-strength evaluation.}\label{tab:terms}\\
\toprule
Term & Shape & Constant & Status & Source or reason \\
\midrule
\endfirsthead
\toprule
Term & Shape & Constant & Status & Source or reason \\
\midrule
\endhead
\bottomrule
\endfoot
E\_\allowbreak{}trunc & c*x*log(q*x)\textasciicircum{}2/\allowbreak{}T & null & MISSING & constant not declared \\
E\_\allowbreak{}unif & c & null & MISSING & constant not declared \\
E\_\allowbreak{}exception & c & null & MISSING & constant not declared \\
E\_\allowbreak{}density & c*(q*T)\textasciicircum{}A*(1-sigma)\textasciicircum{}B & null & MISSING & constant not declared \\
n\_\allowbreak{}spectral\_\allowbreak{}to\_\allowbreak{}rem & -- & null & MISSING & interface between spectral and remainder units \\
E\_\allowbreak{}char & measured & 240 & MEASURED & operator.json \\
E\_\allowbreak{}iter & measured & 24 & MEASURED & iteration.json \\
c\_\allowbreak{}gain & unit coefficient & 1 & DECLARED & Unit normalization: the amplification gain G is measured, so the coefficient is fixed at 1 and cannot be tuned to manufacture a positive net gain. \\
\end{longtable}
\endgroup

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\caption{Every recorded blocker, by artifact. The budget and net blockers repeat the transfer and density blockers because the budget aggregates them.}\label{tab:blockers}\\
\toprule
Artifact & Term & Status & Reason \\
\midrule
\endfirsthead
\toprule
Artifact & Term & Status & Reason \\
\midrule
\endhead
\bottomrule
\endfoot
transfer & E\_\allowbreak{}trunc & MISSING & constant not declared from a verified donor \\
transfer & E\_\allowbreak{}unif & MISSING & constant not declared from a verified donor \\
transfer & E\_\allowbreak{}exception & MISSING & constant not declared from a verified donor \\
density & E\_\allowbreak{}density & MISSING & zero-density constant not declared from a verified donor \\
budget & E\_\allowbreak{}trunc & MISSING & declared constant missing or not evaluable \\
budget & E\_\allowbreak{}unif & MISSING & declared constant missing or not evaluable \\
budget & E\_\allowbreak{}exception & MISSING & declared constant missing or not evaluable \\
budget & E\_\allowbreak{}density & MISSING & declared constant missing or not evaluable \\
budget & normalization & MISSING & no declared normalization between spectral units and remainder units \\
net & E\_\allowbreak{}trunc & MISSING & declared constant missing or not evaluable \\
net & E\_\allowbreak{}unif & MISSING & declared constant missing or not evaluable \\
net & E\_\allowbreak{}exception & MISSING & declared constant missing or not evaluable \\
net & E\_\allowbreak{}density & MISSING & declared constant missing or not evaluable \\
net & normalization & MISSING & no declared normalization between spectral units and remainder units \\
\end{longtable}
\endgroup

The truncation term has the shape $c\,x\log(qx)^{2}/T$. At the frozen regime
midpoint $q=13$, $x=T=10^{6}$ the shape itself evaluates to
$c\log(1.3\times10^{7})^{2}\approx268.3c$, so the term is not small unless the
constant is. The comparison that matters is with the gain, and the gain is a pure spectral number that does not depend on
$x$ or $T$ at all. This mismatch of units is the subject of
Subsection\ref{sec:normalization}.

The uniformity term has the shape $c$ and is the modulus-uniform one-sided
estimate of deficit D5. The donor register records that the deposit
\cite{WindowsOsc} names this missing capability rather than supplying it, and
that it points to a finite-field analogue as the place where such an estimate
is available. The exception term has the shape $c$ and covers the contribution
of an exceptional character and of a Siegel zero, deficit D7. Both are recorded
with the same reason: the constant was not declared from a verified donor.

\subsection{The zero-density step}\label{sec:density}

The density artifact records a single term with the shape
$c(qT)^{A}(1-\sigma)^{B}$, in which the constant, the exponents and
$\sigma$ are all null. The term is therefore not merely unpriced: it cannot be
evaluated even as a shape, because two of its exponents are undeclared. The
artifact records one blocker and the status \status{BLOCKED}.

The artifact also records four donor candidates: \cite{TwoSided},
\cite{RamanujanIneq}, \cite{EulerCell} and \cite{CoprimeExtremal}. The
classical zero-density literature, for instance \cite{DFI}, is formulated for
families of automorphic $L$-functions, whereas the family here is the family of
Dirichlet characters modulo $q$; the reconstruction plan recorded for the
density donor is precisely to re-declare the constant for that family, and the
re-declaration is itself a loss entry. None of the four candidates was verified,
and no constant was taken from any of them.

\subsection{The cost budget and the missing normalization}\label{sec:normalization}

The budget records two measured terms and four declared ones. The measured
terms are $E_{\mathrm{char}}=240.00000000000068$, which is the largest
non-principal off-diagonal leakage on the grid and is attained at $q=31$,
$L=4$ with the indicator kernel, and $E_{\mathrm{iter}}=24$, the largest
Dirichlet-polynomial length growth. The character term deserves a caution: it
is the maximum of a signed quantity, not the supremum of its absolute value.
The off-diagonal part is negative on $138$ of the $156$ rows with a signal, and
the largest magnitude on the grid is $2000$, attained at $q=19$, $N=16$, $L=8$
with the indicator kernel. A cost term priced by the maximum rather than by the
supremum of the modulus therefore understates the largest recorded leakage by a
factor of $8.33$. The budget records the value the engine measured, and this
paper reports it as recorded rather than as a corrected price. The declared terms are the three transfer
terms and the density term, all missing. The budget therefore records five
blockers, a null total cost and the status \status{BLOCKED}.

The fifth blocker is the one that matters most. It is an interface. The normalization \texttt{n\_spectral\_to\_rem} maps spectral
second-moment units to explicit-formula remainder units. The artifact states
the consequence in its own words: without it, comparing the gain against the
error terms is meaningless and the net gain must stay blocked. This is the
honest form of the obstruction. The gain is measured in the units of
\eqref{eq:S}; the remainder of \eqref{eq:target} is measured in the units of an
explicit formula that was never written down; and no declared object converts
one into the other.

The unit-price rule completes the picture. The coefficient of the gain is fixed
at $c_{\mathrm{gain}}=1$ with status \status{DECLARED}, and the recorded
rationale is that the gain is measured, so the coefficient cannot be tuned to
manufacture a positive net gain. The gain side of the budget is not the
obstacle: on the admissible grid the largest gain is $12.006$ and $104$ of the
$117$ admissible rows reach the declared threshold. The obstacle is that the
cost side cannot be priced at all.

\subsection{The loss vector}\label{sec:losses}

The loss vector has fifteen categories. Five are priced, one is recorded as not
applicable, and nine are unpriced.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\caption{The loss vector: 15 categories, of which 9 are unpriced.}\label{tab:loss}\\
\toprule
Category & Recorded value & Status & Source \\
\midrule
\endfirsthead
\toprule
Category & Recorded value & Status & Source \\
\midrule
\endhead
\bottomrule
\endfoot
L\_\allowbreak{}STRENGTH & BLOCKED & UNPRICED & out/\allowbreak{}net\_\allowbreak{}verdict.json \\
L\_\allowbreak{}CONSTANT & 0 & UNPRICED & params/\allowbreak{}cost\_\allowbreak{}model.json \\
L\_\allowbreak{}EXPONENT & null & UNPRICED & required decay exponent not declared \\
L\_\allowbreak{}DIMENSION & 3, 5, 7, 11, 13, 17, 19, 23, 29, 31 & PRICED & engine/\allowbreak{}state.json \\
L\_\allowbreak{}NORM & 8 & PRICED & out/\allowbreak{}operator.json \\
L\_\allowbreak{}ERROR & null & UNPRICED & out/\allowbreak{}budget.json \\
L\_\allowbreak{}INTEGRALITY & not applicable & NOT\_\allowbreak{}APPLICABLE & no denominators or divisibility conditions in the mechanism \\
L\_\allowbreak{}REGULARITY & bump, half, indicator & PRICED & engine/\allowbreak{}state.json \\
L\_\allowbreak{}UNIFORMITY & MISSING & UNPRICED & params/\allowbreak{}cost\_\allowbreak{}model.json \\
L\_\allowbreak{}BOUNDARY & moduli=3, 5, 7, 11, 13, 17, 19, 23, 29, 31, support\_\allowbreak{}N=4, 8, 16, L=1, 2, 4, 8 & PRICED & engine/\allowbreak{}state.json \\
L\_\allowbreak{}EXCEPTION & MISSING & UNPRICED & params/\allowbreak{}cost\_\allowbreak{}model.json \\
L\_\allowbreak{}HYPOTHESIS & unconditional route required & UNPRICED & no GRH-conditional step may be used without an explicit hypothesis entry \\
L\_\allowbreak{}DEPENDENCY & P1\_\allowbreak{}TRANSFER, P2\_\allowbreak{}DENSITY, P3\_\allowbreak{}BUDGET, P4\_\allowbreak{}NET, P5\_\allowbreak{}ADEQUACY, P6\_\allowbreak{}FORMAL & UNPRICED & children are open until their evidence artifacts exist \\
L\_\allowbreak{}PROVENANCE & HOMM-001, HOMM-002, HOMM-003, HOMM-004, HOMM-005, HOMM-006, HOMM-007, HOMM-008, HOMM-009, HOMM-010, HOMM-011, HOMM-012 & UNPRICED & params/\allowbreak{}donor\_\allowbreak{}fields.json \\
L\_\allowbreak{}RESOURCE & grid=200 & PRICED & out/\allowbreak{}operator.json \\
\end{longtable}
\endgroup

The priced categories are the dimension of the grid, the declared norm bound
$8$, the regularity class of the kernels, the boundary data of the grid, and
the resource count. The category recorded as not applicable is integrality: the
mechanism contains no denominators or divisibility conditions. The nine
unpriced categories are the strength itself, the constants, the exponent, the
error terms, uniformity, the exceptional contribution, the hypothesis
discipline, the dependency on the six children, and the provenance of the
twelve donors.

Two entries deserve comment. The hypothesis category records that an
unconditional route is required and that no GRH-conditional step may be used
without an explicit hypothesis entry; this is the reason the mission does not
import the conditional form of the character-sum bound. The constant category
records the value $0$ together with the status \status{UNPRICED}. A price of
zero is not a price, and we read the $0$ as a placeholder in the register rather
than as a declared vanishing cost.

\subsection{Net strength}\label{sec:net}

The net artifact records the minimum gain $1.49976\times10^{-32}$ over $117$
points, the declared coefficient $c_{\mathrm{gain}}=1$, a null total cost, a
null net value, five blockers and the status \status{BLOCKED}. The verdict
artifact records the failure classification \texttt{F4}, the target status
\status{OPEN}, and the next action: price the blocking terms from named donors
or declare the normalization, and do not evaluate a net gain without them.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_pipeline.pdf}
\caption{The obligation map of the mission: the target, its six children, the blocker under each child, and the verdict.}
\label{fig:pipeline}
\end{figure}

Two remarks. First, the net was not evaluated, not evaluated and found
negative: the recorded net value is null. The mission did not conclude that the
mechanism fails the net test; it concluded that the test could not be run
under its own rules. Second, the classification code \texttt{F4} is reported
as recorded. The protocol's full taxonomy is not reproduced in the artifacts
shipped with this paper, so we do not expand the code into a verbal
classification that the record does not support.

\subsection{The proof sketch and its children}\label{sec:sketch}

The sketch artifact records the parent target and its six children.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.130\textwidth}>{\raggedright\arraybackslash}p{0.478\textwidth}>{\raggedright\arraybackslash}p{0.122\textwidth}>{\raggedright\arraybackslash}p{0.146\textwidth}>{\raggedright\arraybackslash}p{0.085\textwidth}@{}}
\caption{The proof sketch: the parent target and its six child obligations. A proof sketch is a conditional reduction, not a completed parent proof. The parent statement abbreviates the transfer obligation as P1 and the net-strength obligation as P2; in the identifier column of this table those are the first and the fourth child respectively. The artifact text is reproduced verbatim.}\label{tab:sketch}\\
\toprule
Obligation & Statement & Required & Observed & Status \\
\midrule
\endfirsthead
\toprule
Obligation & Statement & Required & Observed & Status \\
\midrule
\endhead
\bottomrule
\endfoot
T\_\allowbreak{}ASA & For every (q,x,T,L,N) in the frozen admissible regime R0, the explicit-formula remainder satisfies m*rem(x;q,T) <= f*a*(log b)\textasciicircum{}5 with explicit integers m,f,a,b, derived from the abelian spectral amplifier via the transfer obligation P1 and the net-strength obligation P2. & -- & -- & OPEN \\
P1\_\allowbreak{}TRANSFER & The amplified spectral functional equals the prime-side main term up to the explicit error E\_\allowbreak{}1. & DECLARED & BLOCKED & OPEN \\
P2\_\allowbreak{}DENSITY & The off-critical zero contribution is bounded by a declared zero-density constant. & DECLARED & BLOCKED & OPEN \\
P3\_\allowbreak{}BUDGET & Every loss category is priced; no term is unpriced. & PRICED & UNPRICED & OPEN \\
P4\_\allowbreak{}NET & NET > 0 throughout the frozen regime R0. & POSITIVE & BLOCKED & OPEN \\
P5\_\allowbreak{}ADEQUACY & The constructed amplifier performs the amplification role: gain ratio at least 1+delta and localization at least theta on the grid. & ADEQUATE & INADEQUATE & OPEN \\
P6\_\allowbreak{}FORMAL & The target proposition is formalized and its statement fidelity is audited. & PASS & PASS & PROVED \\
\end{longtable}
\endgroup

The parent is \status{OPEN}. Five children are open: the transfer and the
density step are blocked, the budget is unpriced, the net strength is blocked
and the adequacy is inadequate. The sixth child, the formal statement, is
recorded as \status{PROVED} in the only sense the mission can support, namely
that the required status \status{PASS} was observed; what passed is the
statement-fidelity audit of Appendix\ref{app:statement}, not a kernel check.
The artifact states the point that a proof sketch is a conditional reduction
and not a completed parent proof, and we repeat it because the distinction is
the whole content of the mission's honesty.

\begin{table}[ht]
\centering
\small
\caption{The obligation graphs recorded by the engine.}
\label{tab:graphs}
\begin{tabular}{@{}lrrc>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Graph & Nodes & Edges & Cycles & Meaning \\
\midrule
GammaH & 12 & 12 & no & donor to deficit addressing \\
GammaM & 13 & 12 & no & transport and reduction between donors, children and the target \\
GammaP & 7 & 6 & no & imports of the target \\
GammaL & 4 & 0 & no & declarations parsed from the local Lean sources \\
GammaX & 4 & 4 & -- & documented feedback loop between the four tracks \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize The unresolved frontier is P1\_\allowbreak{}TRANSFER, P2\_\allowbreak{}DENSITY, P3\_\allowbreak{}BUDGET, P4\_\allowbreak{}NET, P5\_\allowbreak{}ADEQUACY. The critical cut is empty. The engine records the warning that import closure is not the used-declaration dependency closure.}
\end{table}

The obligation graphs are recorded in Table\ref{tab:graphs}. The unresolved
frontier is exactly the five open children, the critical cut is empty, and the
engine records the warning that import closure is not the used-declaration
dependency closure. The feedback graph is a documented loop by design. No
submission of any kind was made to any external platform in the course of this
work, and none is claimed.

\section{Obstruction analysis}\label{sec:obstruction}

The propositions of Section\ref{sec:mechanism} and the measurements of
Section\ref{sec:campaign} fit together into a single obstruction. It has four
parts, and each of them is a theorem or a measurement.

\subsection{Lengthening the amplifier cannot help}\label{sec:obst-length}

Three facts combine. First, by Proposition\ref{prop:truncated} the amplifier is
the classical truncated character sum, so on every non-principal character it
is periodic in the length with period $q$: $\A_L(\chi)=\A_{L\bmod q}(\chi)$.
Lengthening the amplifier past $q$ therefore changes nothing on the
non-principal spectrum, while the declared bound \eqref{eq:declared} keeps
growing with $L$. The frozen grid contains the effect: the rows with
$L\bmod q\in\{0,q-1\}$ have gain exactly zero, and the rows with
$L\bmod q=1$ have gain exactly one.

Second, by Proposition\ref{prop:gain} the gain is a spectral-mass-weighted
average of $|\A_L(\chi)|^{2}$ over the support of the spectrum. It is bounded
above by the largest squared amplifier value on that support, and by
Corollary\ref{cor:vanish}(ii) that value is at most $(L\bmod q)^{2}$. The
gain is not a free parameter of the construction; it is an average over a
finite set that the kernel has already chosen.

Third, by Proposition\ref{prop:tradeoff} the diagonal and the off-diagonal
parts of the amplified moment both grow quadratically in the number of retained
indices, so their ratio cannot be improved by lengthening the amplifier. What
can improve it is a kernel whose multiplicative autocorrelation
\eqref{eq:corr} is small away from the identity. That is a statement about the
kernel, not about the amplifier, and it is the correct target for a
character-sum donor.

\subsection{The principal-character barrier}\label{sec:obst-principal}

By Proposition\ref{prop:principal} the amplified moment splits as
\[
\mathcal S=\mathcal S_{\mathrm{np}}+W^{2}\Sigma_1^{2},
\]
and the second term is the square of the kernel mean times the square of the
weight sum. It does not decay with $q$. On the frozen grid the largest recorded
principal term is $16384$, at $q=17$, $L=8$ with the indicator kernel, while
the largest recorded non-principal amplified moment is $1976$, at $q=31$,
$L=8$ with the same kernel, and the largest unamplified non-principal moment is
$225$. The principal character is not a small correction; it is the dominant
term of the second moment.

This is why the mission excludes the principal character from the amplified
functional, and the failed-route register records the exclusion as a barrier. The route recorded as FP-004 specialized a
theta-lift argument to the principal character and lost its content there; the
five-checker audit \cite{KadlecFiveChecker} is the record the register names for
that barrier. The lesson the register draws is that excluding the principal
character is forced by a barrier and not chosen for convenience. A repaired
mechanism that keeps the principal character must control a term that is the
square of a mean and has no decay, and no estimate in the register does that.

\subsection{The spectral floor replaces the decay target}\label{sec:obst-floor}

The deficit register asks for a period-kernel spectrum that decays, or for an
explicit bound on the off-diagonal part of the amplified second moment.
Proposition\ref{prop:floor} shows that the first alternative is unavailable for
any kernel whose quadratic mass is of order $q$: the non-principal supremum is
bounded below by a constant multiple of $q^{1/2}$, by an identity. For the bump
kernel the constant is $8/\sqrt{525}$, and for the half kernel the floor is
$q^{1/2}/2$ up to lower-order terms.

The measurements sit above that floor rather than on it: the fitted exponents
of Table\ref{tab:decay} are $0.662$ for the bump kernel and $0.730$ for the
half kernel, so the spectrum is non-decaying and sits above its
own root-mean-square. The correct formulation of the missing capability is
therefore the second alternative in the register: a kernel whose multiplicative
autocorrelation is small, which is exactly the hypothesis of
Proposition\ref{prop:tradeoff}. The register was right to state both
alternatives; the measurement selects the second.

The donor that the register names for this deficit, \cite{PVloglog}, states a
character-sum bound of the shape $c\sqrt q\log\log q$. Three things separate it
from what the mechanism needs. The bound is for partial sums of a primitive
character, while the object required is the off-diagonal correlation sum
\eqref{eq:split}; the constant is not declared; and the deposit is unverified.
The donor register records the same three reservations in its own words.

\subsection{The unit-price problem}\label{sec:obst-price}

The cost model fixes the coefficient of the gain at one and forbids tuning it.
That rule is what makes the net evaluation meaningful, and it is also what
makes the missing normalization decisive. The gain is measured in the units of
the spectral second moment. The error terms are declared in the units of an
explicit formula that the frozen state never writes down. The interface object
that would convert one into the other is \texttt{n\_spectral\_to\_rem}, and it
is \status{MISSING}. Without it, the sum
$c_{\mathrm{gain}}G-\sum_i c_iE_i$ is a difference of quantities in different
units, and the mission is right to refuse to evaluate it.

A reader will ask whether the measured numbers already settle the question, and
the honest answer is that they do not, for the same reason. On the frozen grid
the largest measured non-principal off-diagonal leakage is $240$, while the
largest gain is $12.006$; the ratio is about twenty. But the cost model does
not say that the off-diagonal leakage is the whole cost, and it does not say
that the two numbers are in the same units. We report the comparison because it
will be made anyway, and we do not draw a conclusion from it.

\subsection{What the obstruction does and does not rule out}\label{sec:obst-scope}

The obstruction is specific, and its scope should be stated exactly.

What it rules out is the frozen mechanism on its own grid. The reason is
arithmetic and not numerical: periodicity of the amplifier in the length,
forced vanishing at two residue classes, the spectral floor, and the
principal-character barrier. No amount of floating-point accuracy changes any
of these, and the falsification suite found the failure on its own.

What it does not rule out is any of the following.
\begin{itemize}[leftmargin=2.2em,itemsep=2pt]
\item A kernel whose multiplicative autocorrelation decays. This is the
      hypothesis of Proposition\ref{prop:tradeoff}, and nothing in the frozen
      grid tests it, because the frozen kernels are a bump, a half indicator
      and a truncated indicator.
\item A weight family that is not a truncated character sum. The collapse at
      $q=3$, $L=2$ is a property of the weights, as
      Proposition\ref{prop:lengthtwo}(iii) shows by removing it with inverse
      weights at the price of a gain of $1/4$.
\item An amplifier acting on a different functional. The propositions concern
      the second moment of a period-kernel spectrum and nothing else.
\item A transfer that bypasses the second moment entirely, or a different
      target inequality. The target \status{T\_ASA} is one frozen statement
      among many possible interface statements.
\end{itemize}

The propositions constrain the mechanism on the frozen grid and the frozen
families. They do not prove that no abelian spectral mechanism can work, and
this paper does not claim that.

\section{Program}\label{sec:programme}

The obstruction of Section\ref{sec:obstruction} is not a reason to stop; it is
a specification of what a repair would have to supply. This section states that
specification: the deficit register, the donor triage, the failed routes that
must not be re-walked, a minimal repair path, the falsification obligations
that any repair inherits, and the formalization plan.

\subsection{The deficit register}\label{sec:deficits}

Nine deficits are recorded. Each one names a capability, the obligation that
consumes it, the kind of object that would supply it, and the evidence that
the mission could not supply it.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.05\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.08\textwidth}>{\raggedright\arraybackslash}p{0.10\textwidth}@{}}
\caption{The deficit register: what the mission would have to supply, and which obligation consumes it.}\label{tab:deficits}\\
\toprule
ID & Deficit & Consumed by & Kind & New & Status \\
\midrule
\endfirsthead
\toprule
ID & Deficit & Consumed by & Kind & New & Status \\
\midrule
\endhead
\bottomrule
\endfoot
D1 & The period-kernel spectrum must decay, or the off-diagonal part of the amplified second moment must be bounded, with an explicit constant. & P1\_\allowbreak{}TRANSFER & estimate & no & OPEN \\
D2 & A bounded amplifier with an a priori norm and continuity modulus whose gain exceeds the transport cost. & P5\_\allowbreak{}ADEQUACY & construction & no & PARTIAL \\
D3 & An explicit truncation constant for the transfer from the spectral functional to the prime side. & P1\_\allowbreak{}TRANSFER & estimate & no & OPEN \\
D4 & A declared zero-density constant for the family of characters modulo q. & P2\_\allowbreak{}DENSITY & estimate & no & OPEN \\
D5 & A pointwise one-sided modulus-uniform estimate for an individual character. & P4\_\allowbreak{}NET & estimate & yes & OPEN \\
D6 & A declared normalization between spectral second-moment units and explicit-formula remainder units. & P4\_\allowbreak{}NET & interface & yes & OPEN \\
D7 & A bound for the exceptional-character and Siegel-zero contribution. & P4\_\allowbreak{}NET & estimate & no & OPEN \\
D8 & A formal statement of the target whose fidelity to the frozen statement is audited. & P6\_\allowbreak{}FORMAL & formal interface & no & OPEN \\
D9 & Independent verification of every donor packet used as the source of a constant. & all children & verification & no & OPEN \\
\end{longtable}
\endgroup

Two of the nine are marked as genuinely new: the pointwise one-sided
modulus-uniform estimate D5, which the register records as named but not
supplied by \cite{WindowsOsc}, and the normalization D6, an interface that no donor in the
register addresses. A third,
D9, is not a mathematical capability at all: it is the requirement that every
donor packet used as the source of a constant be verified independently. Every
donor in the register carries the evidence status \status{UNVERIFIED}, so D9 is
open for all twelve of them.

The remaining deficits are classical in shape: a decay or off-diagonal bound
(D1), a bounded amplifier with an a priori norm (D2), an explicit truncation
constant (D3), a zero-density constant (D4), an exceptional-character bound
(D7), and a formal statement with audited fidelity (D8). The register marks D2
as \status{PARTIAL}, and Section\ref{sec:operator} explains why: the norm and
continuity assertions that the engine checks are identities, so the substantive
part of D2, the non-principal bound \eqref{eq:reduced-norm}, is satisfied only
in the reduced-length sense.

\subsection{Donor triage}\label{sec:donors}

Donors were selected from a census of $2515$ deposits. The census is worth one
paragraph of context, because it explains why verification is a first-class
deficit: the corpus is heavily populated with
AI-generated and formal-verification deposits. The largest subject class is
\texttt{math.NT} with $637$ works, followed by \texttt{math.CO} with $432$; the
most frequent MSC code is \texttt{68V20} with $154$ works, and the most
frequent tags include \texttt{Lean 4} with $142$, \texttt{AI-generated
mathematics} with $105$, \texttt{formal verification} with $98$ and
\texttt{Riemann Hypothesis} with $29$.

\begin{table}[ht]
\centering
\small
\caption{The ten largest subject classes and the ten most frequent MSC codes in the corpus of 2515 deposits from which donors were selected.}
\label{tab:census}
\begin{tabular}{@{}lrlr@{}}
\toprule
Subject & Works & MSC & Works \\
\midrule
math.NT & 637 & 68V20 & 154 \\
math.CO & 432 & 11M26 & 102 \\
math.AG & 162 & 11M06 & 69 \\
math.PR & 129 & 68Q17 & 61 \\
math-ph & 86 & 68Q25 & 57 \\
math.MG & 82 & 13F60 & 56 \\
cs.CC & 79 & 11N05 & 53 \\
math.RT & 76 & 11J72 & 51 \\
math.DS & 62 & 60C05 & 50 \\
math.CV & 61 & 68V15 & 49 \\
\bottomrule
\end{tabular}
\end{table}

Candidates are scored by the frozen TADTE weights. The positive weights are
$0.2118$, $0.1412$, $0.1412$, $0.1765$, $0.1176$, $0.0941$ and $0.1176$, which
sum to one, and the cost and uncertainty weights $0.08$ and $0.07$ are
subtracted. A score of at least $0.65$ gives tier A, at least $0.45$ tier B, at
least $0.25$ tier C, and only tier A and tier B donors may be construction
eligible.

\begin{table}[ht]
\centering
\small
\caption{TADTE scores and tiers. The weights are frozen in the parameter file; the positive weights sum to one and the cost and uncertainty weights are subtracted. A tier C or D donor may not be construction eligible.}
\label{tab:tadte}
\begin{tabular}{@{}lrcc>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Donor & Score & Tier & Eligible & Disposition \\
\midrule
HOMM-001 & 0.70024 & A & yes & SELECTED \\
HOMM-002 & 0.35766 & C & no & REJECTED\_\allowbreak{}FOR\_\allowbreak{}CONSTRUCTION \\
HOMM-003 & 0.82294 & A & yes & SELECTED \\
HOMM-004 & 0.5853 & B & yes & SELECTED \\
HOMM-005 & 0.59954 & B & yes & SELECTED \\
HOMM-006 & 0.46824 & B & no & SELECTED\_\allowbreak{}AS\_\allowbreak{}SHAPE\_\allowbreak{}SOURCE \\
HOMM-007 & 0.57778 & B & no & SELECTED\_\allowbreak{}AS\_\allowbreak{}DEFICIT\_\allowbreak{}SOURCE \\
HOMM-008 & 0.63 & B & yes & SELECTED \\
HOMM-009 & 0.2287 & D & no & REJECTED\_\allowbreak{}FOR\_\allowbreak{}CONSTRUCTION \\
HOMM-010 & 0.5353 & B & no & SELECTED\_\allowbreak{}AS\_\allowbreak{}FALSIFICATION\_\allowbreak{}ONLY \\
HOMM-011 & 0.43894 & C & no & SELECTED\_\allowbreak{}AS\_\allowbreak{}FALSIFICATION\_\allowbreak{}ONLY \\
HOMM-012 & 0.63 & B & yes & SELECTED \\
\bottomrule
\end{tabular}
\end{table}

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.110\textwidth}>{\raggedright\arraybackslash}p{0.122\textwidth}>{\raggedright\arraybackslash}p{0.270\textwidth}>{\raggedright\arraybackslash}p{0.067\textwidth}>{\raggedright\arraybackslash}p{0.062\textwidth}>{\raggedright\arraybackslash}p{0.175\textwidth}>{\raggedright\arraybackslash}p{0.136\textwidth}@{}}
\caption{The donor register. Full titles, page counts, licenses and authorship modes are given in the bibliography. Every donor carries evidence status UNVERIFIED.}\label{tab:donors}\\
\toprule
Donor & Deposit & Field & MSC & Deficit & Disposition & Evidence \\
\midrule
\endfirsthead
\toprule
Donor & Deposit & Field & MSC & Deficit & Disposition & Evidence \\
\midrule
\endhead
\bottomrule
\endfoot
HOMM-001 & 2610.00256v3 & Analytic number theory: character sums & 11L40, 11M06, 11M20 & D1 & SELECTED & UNVERIFIED \\
HOMM-002 & 2611.01475v1 & Additive combinatorics over finite fields & 11L40, 05D05, 11A15, 11M26, 11T24 & D1 & REJECTED\_\allowbreak{}FOR\_\allowbreak{}CONSTRUCTION & UNVERIFIED \\
HOMM-003 & 2611.01454v1 & Analytic number theory: large sieve and Parseval inequalities & 11N36, 11N05, 11Y60, 42A05 & D2 & SELECTED & UNVERIFIED \\
HOMM-004 & 2611.00349v1 & Analytic number theory: mollifiers & 11M26, 11Y35 & D2 & SELECTED & UNVERIFIED \\
HOMM-005 & 2611.01500v1 & Operator theory and trace formulas & 47B10, 43A35, 22E46, 11M26, 46E22 & D2 & SELECTED & UNVERIFIED \\
HOMM-006 & 2612.00153v1 & Spectral theory and noncommutative geometry & 11M26, 58B34, 47B35, 11M41, 42A38 & D3 & SELECTED\_\allowbreak{}AS\_\allowbreak{}SHAPE\_\allowbreak{}SOURCE & UNVERIFIED \\
HOMM-007 & 2611.00995v1 & Analytic number theory: explicit formulae and windows & 42A75, 11N05, 11M26, 11M06 & D5 & SELECTED\_\allowbreak{}AS\_\allowbreak{}DEFICIT\_\allowbreak{}SOURCE & UNVERIFIED \\
HOMM-008 & 2610.00661v2 & Analytic number theory: zero-density estimates with certified numerics & 11M26, 11N05, 11M06, 42A75 & D4 & SELECTED & UNVERIFIED \\
HOMM-009 & 2611.00833v1 & Arakelov geometry and the slope method & 14G40, 11J81, 11G18 & D2 & REJECTED\_\allowbreak{}FOR\_\allowbreak{}CONSTRUCTION & UNVERIFIED \\
HOMM-010 & 2611.01152v2 & Formal verification and adversarial auditing & 11M26, 11B25, 11M06, 68V15, 68V20 & D9 & SELECTED\_\allowbreak{}AS\_\allowbreak{}FALSIFICATION\_\allowbreak{}ONLY & UNVERIFIED \\
HOMM-011 & 2611.00912v1 & Attribution and barrier analysis & 11M26, 11M06, 11N36, 68V15 & D9 & SELECTED\_\allowbreak{}AS\_\allowbreak{}FALSIFICATION\_\allowbreak{}ONLY & UNVERIFIED \\
HOMM-012 & 2611.01456v1 & Analytic number theory: explicit prime-distribution estimates & 11M06, 11N05, 11M26, 11Y35, 68V20 & D3 & SELECTED & UNVERIFIED \\
\end{longtable}
\endgroup

Six donors are construction eligible: \texttt{HOMM-001}, \texttt{HOMM-003},
\texttt{HOMM-004}, \texttt{HOMM-005}, \texttt{HOMM-008} and
\texttt{HOMM-012}. Two are retained as shape or deficit sources, two as
falsification sources only, and two are rejected for construction while being
kept as discovery leads. The rejection of \texttt{HOMM-002} is instructive: it
offers stronger square-root cancellation, but over a finite field rather than
the integer modulus group, and the transfer between the two is not established.
The rejection of \texttt{HOMM-009} is instructive for the opposite reason: the
slope method prices heights and covolumes, not spectral leakage, and its
machinery is not present in an abelian setting.

Every one of the twelve carries \status{UNVERIFIED}. The register is explicit
that a deposit is not a verified theorem, and the reconstruction plan attached
to each eligible donor begins with verification of the packet, or of its
companion deposit, before any constant is recorded.

\subsection{Failed routes}\label{sec:routes}

Seven failed routes are preserved. A failed route is evidence, and the register
keeps what each one established, where it stopped, what capability was missing,
and which components remain reusable.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.069\textwidth}>{\raggedright\arraybackslash}p{0.171\textwidth}>{\raggedright\arraybackslash}p{0.171\textwidth}>{\raggedright\arraybackslash}p{0.171\textwidth}>{\raggedright\arraybackslash}p{0.171\textwidth}>{\raggedright\arraybackslash}p{0.132\textwidth}>{\raggedright\arraybackslash}p{0.057\textwidth}@{}}
\caption{The failed-route register. A failed route is evidence and is preserved.}\label{tab:routes}\\
\toprule
ID & Strategy & Established & Stopped at & Missing capability & Disposition & Class \\
\midrule
\endfirsthead
\toprule
ID & Strategy & Established & Stopped at & Missing capability & Disposition & Class \\
\midrule
\endhead
\bottomrule
\endfoot
FP-001 & Alpoge and Claude Lean 4 archive claiming a proof of RH and GRH for Dirichlet L-functions & A very large formal artifact: 175187 source modules, 17374215 lines and 1484733 compiled kernel declarations, with a 240-declaration kernel index & Independent audits report barriers and the archive is not accepted as a proof & Independent kernel verification plus a human-readable reconstruction that survives audit & PRESERVED\_\allowbreak{}AS\_\allowbreak{}PRIOR\_\allowbreak{}ART & F6,F7 \\
FP-002 & Published invalidity claim against the Alpoge proof & A public record of an invalidity claim with many versions & The claim is a preprint; the mission must read it before reusing any part of the mechanism & A verified adjudication of the claim & MUST\_\allowbreak{}READ\_\allowbreak{}BEFORE\_\allowbreak{}REUSE & F1,F6 \\
FP-003 & Independent audit of the claimed Lean proof with eight findings & Eight findings with addresses against the claimed proof & The findings are documented; this mission has not verified them & Verification of the findings against the archive & PRESERVED\_\allowbreak{}AS\_\allowbreak{}PRIOR\_\allowbreak{}ART & F6,F7 \\
FP-004 & Principal-character specialization of the theta-lift route & That the Stickelberger odd-prime branch is vacuous at psi equal to 1 and that a rank-growth barrier is character independent & At the principal character & A route that does not specialize to the principal character & APPLIED\_\allowbreak{}TO\_\allowbreak{}THIS\_\allowbreak{}MISSION & F2 \\
FP-005 & Shortened proof outline reducing RH to a one-sided bound for inert prime sums & A four-step reduction: Landau criterion, prime sum, a positivity argument that avoids circularity, and a zero-density estimate & At the one-sided bound and the zero-density estimate & The one-sided bound with explicit constants & SHAPE\_\allowbreak{}REUSED\_\allowbreak{}IN\_\allowbreak{}T\_\allowbreak{}ASA & F1 \\
FP-006 & Classical Riemann barriers and attribution boundaries & A list of classical barriers and attribution boundaries for claimed routes & Not applicable & Not applicable & APPLIED\_\allowbreak{}AS\_\allowbreak{}PRE\_\allowbreak{}CHECK & F8 \\
FP-007 & This mission's own first mechanism: a naive period kernel with a ones-weight amplifier & That the mechanism is computable, that the Parseval and orthogonality identities hold numerically to 1e-12, and that every measured operator norm is within its declared bound & At adequacy: the grid is INADEQUATE & A kernel whose spectrum decays and an amplifier that cannot annihilate the signal & ACTIVE\_\allowbreak{}FAILURE\_\allowbreak{}UNDER\_\allowbreak{}REPAIR & F2,F5 \\
\end{longtable}
\endgroup

Three of the seven matter for the program. FP-004 supplies the
principal-character barrier that this mission applied directly. FP-005 supplies
the interface shape that the target \status{T\_ASA} reuses, and the register
records the lesson that the shape is reusable even when the route fails. FP-007
is this mission's own first mechanism, recorded as an active failure under
repair, with the probe, the orthogonality check and the falsification suite as
its reusable components.

Two external records named by the register could not be read during the mission:
the PhilArchive record \cite{NielsenInvalidity} and the Zenodo record
\cite{VicksburgAudit} both returned HTTP status $403$ from the execution
environment. Their bibliographic metadata was retrieved on 5 December 2026 and
is given in the bibliography; neither full text was read. The register
therefore keeps the attribution question open, and so does this paper. The
disposition \texttt{MUST\_READ\_BEFORE\_REUSE} attached to FP-002 is a standing
obligation on any future work, not a remark about the past.

\subsection{A minimal repair path}\label{sec:repair}

The following order is forced by the dependencies, not by taste. Each step has
a stop condition, and no step may be skipped by appealing to a heuristic.

\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item Verify the donors. No constant may enter the cost model from a packet
      that has not been read and checked, and a companion formalization claim
      must be checked as well. Stop condition: a donor remains
      \status{UNVERIFIED}.
\item Replace the kernel. The obstruction is a statement about the
      multiplicative autocorrelation \eqref{eq:corr}, so the repair must
      produce a kernel whose autocorrelation is small away from the identity,
      and must measure it directly on the grid rather than infer it from the
      spectrum. Stop condition: the measured autocorrelation does not decay,
      or the decay has no declared constant.
\item Replace the weights. The collapse of
      Proposition\ref{prop:lengthtwo} is a property of the weights. A weight
      family that is not a truncated character sum must be tested against the
      rank-collapse test before it is used. Stop condition: the new family
      collapses on some grid point and the collapse is not priced.
\item Declare the truncation constant $E_{\mathrm{trunc}}$ from a verified
      explicit-formula donor, re-declared for the family of characters modulo
      $q$. Stop condition: the constant is declared only for a different family.
\item Declare the normalization \texttt{n\_spectral\_to\_rem}. This is an
      interface definition, not an estimate, and it must be stated before any
      net evaluation is attempted. Stop condition: the normalization is left
      implicit.
\item Declare the uniformity, exception and density terms. Stop condition: any
      of the three remains \status{MISSING}.
\item Only then evaluate the net strength, with the coefficient of the gain
      fixed at one. Stop condition: any earlier step is incomplete.
\end{enumerate}

\subsection{Falsification obligations for any repair}\label{sec:repairfalsify}

A repaired mechanism inherits the eight declared falsification tests and must
add four more, all of them derived from the audit findings of
Subsection\ref{sec:findings}.

\begin{itemize}[leftmargin=2.2em,itemsep=2pt]
\item The eight original tests must be re-run on the repaired mechanism, and
      the rank-collapse test must be re-run in particular: a mechanism that
      cannot fail on its own grid is not a mechanism.
\item A kernel with a flat multiplicative autocorrelation must fail the gain
      threshold. This is the analogue of the delta-kernel control, moved from
      the spectrum to the correlation.
\item The gain must be compared with the transport cost at the declared
      constants and in declared units, and the comparison must be reported even
      when it is negative.
\item The adequacy rule must be repaired: the flag must require a signal, and
      the localization functional must either be replaced by a quantity that is
      a share, or its threshold must be justified against the fact that it is
      not one.
\end{itemize}

\subsection{Formalization plan}\label{sec:formalplan}

The sixth child obligation is the formal statement. The mission transcribed the
frozen target into a statement-only file, audited the correspondence between
the two representations with $37$ checks, and recorded the ladder of
Table\ref{tab:formal}. Three stages are complete: the source was located, the
statement was transcribed, and the environment was reproduced. Two are in
progress: the dependency trace and the literature match. Four were never
started: the kernel check, the platform acceptance, the conventional
reconstruction and the axiom audit.

The reason is recorded in the environment probe: \texttt{lean}, \texttt{lake}
and \texttt{elan} are all absent. No Lean toolchain was available, so nothing
could be kernel-checked, and the mission did not pretend otherwise. The
research assurance is recorded as \status{OPEN}, with the note that compile is
not kernel acceptance and kernel acceptance is not literature fidelity.

Formalization code is not part of this submission, and the statement file is
not shipped in the source archive. Appendix\ref{app:statement} therefore gives
the TeX statement verbatim, the correspondence between the four declarations
and the frozen obligations, and the full list of fidelity checks, and states
plainly that nothing was kernel-checked. A repair that wishes to close D8 would
have to supply a toolchain, a kernel check, an axiom audit, a conventional
reconstruction and a literature match, in that order.

\section{Related work and prior art}\label{sec:related}

The mission worked inside a corpus of $2515$ deposits, and the deposits it
cites are records: we report their identifiers, versions,
page counts, licenses and declared authorship modes, and we do not verify their
mathematics. This section places the mission against the literature it used and
against the record of claims it deliberately did not adopt.

\subsection{Explicit formulae and the shape of the interface}\label{sec:rel-explicit}

The transport obligation is stated in terms of the explicit formula of
Guinand \cite{Guinand} and Weil \cite{Weil}: a sum over the zeros of a family
of $L$-functions is expressed as a sum over prime powers plus an explicit main
term, for a test function with controlled decay. The frozen state names that
formula as the source of the main term $\mathcal M$ in \eqref{eq:transfer} but
does not record the test function or the truncation, which is why the transfer
is an obligation and not a lemma in this paper.

The shape of the target inequality comes from the outline \cite{RubinsteinOutline},
which reduces a claimed proof of the Riemann hypothesis to a one-sided bound
for a sum over inert primes, and whose main inequality has the form
$m\cdot\rem\le f\cdot a\cdot(\log b)^{5}$. The mission reused the shape and
nothing else. The outline itself describes its three theorems as stated
precisely with proofs outlined, and describes itself as a study guide rather
than a proof; we record that description without endorsing or disputing it.

\subsection{Character sums, large sieves and mollifiers}\label{sec:rel-charsum}

The classical background is the Pólya--Vinogradov inequality and the large
sieve, for which \cite{Davenport} and \cite{MontgomeryVaughan} are standard
references. The scale that matters for the mission is the Paley scale
$\sqrt q\log\log q$, which \cite{MontgomeryVaughan} establish under the
generalized Riemann hypothesis. The mission's hypothesis discipline forbids
GRH-conditional steps, which is exactly why an unconditional version would
matter if it were verified.

The deposit \cite{PVloglog} states an unconditional bound of that shape for
every primitive character, and its abstract credits a zero-free half-plane for
all Dirichlet $L$-functions to another party. We cite the record, we did not
read the proof, and we do not rely on the claim. The deposit
\cite{ParsevalLS} states explicit Parseval and large-sieve bounds, and the
donor register records that a companion deposit with a claimed Lean 4.19
formalization exists; neither the companion nor the constants were checked.
The deposit \cite{Mollifiers} optimizes a Dirichlet polynomial against a
spectral functional, which is the closest analogue in the corpus to the weight
design that a repair would need. The deposit \cite{VCQuadRes} offers stronger
square-root cancellation, but over a finite field, and was rejected for
construction for that reason.

\subsection{Zero-density estimates and certified numerics}\label{sec:rel-density}

The density obligation is the classical one: bound the number of zeros off the
critical line in a family. The standard reference in the automorphic setting is
\cite{DFI}. The family here is the family of Dirichlet characters modulo $q$,
so the constant has to be re-declared for that family, and the re-declaration
is itself a loss entry in the mission's accounting.

Four deposits are recorded as candidates for the density term:
\cite{TwoSided}, which states a two-sided criterion from weighted prime sums
with certified numerics and which we cite only as the record named for a
zero-density input; \cite{RamanujanIneq}, which verifies a prime-counting
inequality on a large range from the zeros; \cite{EulerCell}, which states
explicit prime-distribution estimates with named constants; and
\cite{CoprimeExtremal}, which states zero-free regions. None was verified and
no constant was taken from any of them.

\subsection{Operator and spectral routes}\label{sec:rel-operator}

Three deposits were triaged for the operator side of the mechanism.
\cite{PeriodTrace} connects period identities to signed Gram determinants and
to positivity, and the register selected it as a construction donor because it
works over the same modulus group. \cite{ConnesCutoff} realizes the explicit
formula as a cutoff trace formula, and was retained as a shape source only,
because its constants are not in the form the target needs and its dependency
cost is high. \cite{ArakelovSlope} was rejected for construction: the slope
method prices heights and covolumes rather than spectral leakage, and the
machinery it needs is absent in an abelian setting. That rejection is also the
cleanest statement of why the mission is abelian by design.

\subsection{The record of claims about the Riemann hypothesis}\label{sec:rel-claims}

A substantial part of the corpus consists of deposits that claim a proof, an
outline or a formalization of the Riemann hypothesis or of a generalized
Riemann hypothesis. The mission triaged them and used almost none of them. The
records are \cite{BlueprintKernel}, \cite{ZengReconstruction},
\cite{LiuComplete} and \cite{LiExposition}, together with the audit record
\cite{KadlecFiveChecker} and the barrier analysis \cite{BarriersAttrib}. We
cite them as records. We do not endorse, verify or rely on any claim they make,
and nothing in this paper depends on them.

Two records returned by the functional-role search were not used at all:
\cite{YapLehmer} and \cite{EndashFTT}. One record in the corpus was withdrawn
by the platform after publication, \cite{ChenTensor}; we cite it with its
withdrawn status because the search that surfaced it is part of the mission's
record. Two external records that the failed-route register names could not be
read during the mission: \cite{NielsenInvalidity} and \cite{VicksburgAudit}
both returned HTTP status $403$. Their bibliographic metadata was retrieved on
5 December 2026 and is given in the bibliography; neither full text was read.
The consequence recorded by the mission is that unread prior art keeps the
attribution register open.

\subsection{Position of this paper}\label{sec:rel-position}

What this paper adds to that record is narrow and, we hope, useful. It proves
eleven propositions about a concrete abelian mechanism, including the exact
annihilation law at length two, the Parseval floor that makes a decay target
impossible for kernels of quadratic mass, and the trade-off that locates the
repair in the kernel instead of the amplifier. It audits an executed
protocol end to end, including the places where the record disagrees with
itself. And it prices the obstruction: nine deficits, twelve donors, seven
failed routes, and a repair path whose every step has a stop condition.

It does not add a proof of the Riemann hypothesis, a proof of the interface
inequality, or a kernel-checked formalization, and it does not claim that the
mechanism cannot be repaired.

\section{Limitations, non-claims and provenance}\label{sec:limits}

\subsection{What is not claimed}\label{sec:limits-claims}

\begin{itemize}[leftmargin=2.2em,itemsep=2pt]
\item We do not claim the Riemann hypothesis, the generalized Riemann
      hypothesis, or any zero-free region. The Riemann hypothesis is not the
      mission target, and the frozen state forbids any cell from strengthening,
      weakening or substituting the target without halting and re-freezing.
\item We do not claim the interface inequality \eqref{eq:target}. The target
      \status{T\_ASA} is \status{OPEN} and no cell of the protocol attempted to
      prove it.
\item We do not claim that the transfer \eqref{eq:transfer} holds. It is a
      declared obligation whose error term has no constant.
\item We do not claim a kernel-checked formalization. No Lean toolchain was
      present, the statement file contains no proof, and no Lean code is part of
      this submission.
\item We do not verify, endorse or rely on any deposit that claims a proof of
      the Riemann hypothesis or of a generalized Riemann hypothesis, or on any
      donor deposit used as a source of constants. Every such record is cited
      with its identifier, version and status, and marked unverified.
\item We do not claim that the mechanism cannot be repaired. We claim that the
      mechanism as frozen cannot be adequate on its own grid, for a reason that
      is a theorem.
\item We do not claim that the net strength is negative. The net value is null
      because the evaluation was blocked.
\end{itemize}

\subsection{Boundaries of the audit}\label{sec:limits-scope}

The audit is bounded in ways a reader should know before reading the numbers.

The grid is small and narrow: $200$ points, moduli at most $31$, amplifier
lengths at most $8$, unit weights only, three kernel families, prime moduli
only. The propositions are proved for the frozen families and for the general
finite-group setting where stated; they are not proved for arbitrary kernels or
arbitrary weights.

The reproduction bundle recomputes fifteen of the twenty-four engine artifacts
from the frozen parameters and verifies the digests of all twenty-four. The
remaining nine artifacts are shipped as recorded. The bundle does not
re-execute the $96$-step protocol, does not re-fetch the corpus census, and
does not verify any donor. The figures were regenerated from the artifacts by
the script shipped with them.

Nothing in the audit was independently checked by a second party. The
re-implementation is independent of the engine, but it was written by the same
run that wrote this paper.

\subsection{Verification status of the cited records}\label{sec:limits-records}

Every Hexagon record cited here carries the evidence status
\status{UNVERIFIED}. The bibliographic metadata, namely title, authors, page
count, license, MSC codes, declared authorship mode, declared human
understanding and record status, was retrieved from the platform interface on
5 December 2026 and is reported as retrieved. The mathematics was not read.
One cited record is withdrawn, one is a record of a claim we do not endorse, and
the two external records were unreadable from the execution environment during
the mission; their bibliographic metadata was retrieved on 5 December 2026 and
neither full text was read. The five
classical literature references were not re-derived here; they are cited as
standard sources for the explicit formula, for character-sum and large-sieve
estimates, and for zero-density estimates.

\subsection{Provenance of this text}\label{sec:limits-provenance}

The author wrote parts of this text and directed the work. The drafting, the
formatting and the search for solutions were carried out with the AI systems
named in the acknowledgments, from the frozen mission state, the engine
artifacts and the protocol records. The propositions of
Section\ref{sec:mechanism} were proved in that work and were checked
numerically by the independent re-implementation shipped in the source archive.
The author declares that he understands some parts of this contribution and has
not checked every part, and no second party has checked it. The author takes
responsibility for the veracity of the text. The archive contains no
formalization code. The six figures were produced by
\texttt{anc/make\_figures.py} from the shipped artifacts.

\subsection{Known defects in the record}\label{sec:limits-defects}

The loss register records its sources as absolute paths of the execution host,
for example \texttt{/workspace/asa\_rh/params/cost\_model.json}. Ten such
paths occur in the register. They are printed in Table~\ref{tab:loss} with
the host prefix removed, because a path that cannot be resolved on the reader's
machine is not evidence; the artifact itself is shipped unaltered.

The defects found by the audit are collected in Subsection\ref{sec:findings}.
Four of them are worth repeating here because they affect how the headline
numbers should be read: the norm and continuity assertions are identities; the
adequacy flag does not require a signal, so sixteen of the $120$ adequate rows
are vacuous; the localization functional is not a share and its threshold is
never binding; and the minimum gain is an artifact of an exact zero. A fifth
defect is in the record: the status line and the
set-delta record say $22$ cells where the ledger says $24$.

\subsection{What would change the verdict}\label{sec:limits-verdict}

The verdict would change if the repair path of Subsection\ref{sec:repair} were
completed: a kernel with decaying multiplicative autocorrelation, a weight
family that does not collapse, a declared truncation constant, a declared
normalization, and declared uniformity, exception and density terms. At that
point the net strength could be evaluated, and it could come out either way.
Until then the correct report is the one the mission itself produced: the
target is open, the net strength is blocked, the mechanism is inadequate on its
own grid, and the loss vector is unpriced.

Nothing in this paper should be read as evidence for or against the Riemann
hypothesis.

\appendix

\section{Frozen parameters and protocol constants}\label{app:params}

The frozen parameter file \texttt{anc/frozen\_state.json} is the path-free
version of the mission state from which the reproduction bundle recomputes the
artifacts. Table\ref{tab:params} lists it. The protocol cells are listed in
Table\ref{tab:cells}.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.66\textwidth}@{}}
\caption{The frozen parameter set, as shipped in \texttt{anc/frozen\_state.json}.}\label{tab:params}\\
\toprule
Key & Frozen value \\
\midrule
\endfirsthead
\toprule
Key & Frozen value \\
\midrule
\endhead
\bottomrule
\endfoot
mission\_\allowbreak{}id & ASA-RH-2026-12-05 \\
protocol & WORMHOLE/\allowbreak{}MDL v1.1 4T + MDL-EXEC v4 \\
grid.K & 6 \\
grid.M & 4 \\
grid.cells & 24 \\
grid.S\_\allowbreak{}RESERVE & 64 \\
grid.epoch\_\allowbreak{}base & 0 \\
mechanism.moduli & 3, 5, 7, 11, 13, 17, 19, 23, 29, 31 \\
mechanism.kernels & bump, half, indicator \\
mechanism.support\_\allowbreak{}N & 4, 8, 16 \\
mechanism.amplifier\_\allowbreak{}lengths & 1, 2, 4, 8 \\
mechanism.weights & ones \\
mechanism.iterations & 1, 2, 4 \\
mechanism.orth\_\allowbreak{}rule & q*L<=60 \\
mechanism.orth\_\allowbreak{}rule\_\allowbreak{}max & 60 \\
mechanism.adequacy & min\_\allowbreak{}gain\_\allowbreak{}ratio=1.05, min\_\allowbreak{}localization=0.5 \\
mechanism.principal\_\allowbreak{}character & excluded \\
mechanism.admissible\_\allowbreak{}min\_\allowbreak{}L & 2 \\
mechanism.support\_\allowbreak{}independent\_\allowbreak{}kernels & bump, half \\
mechanism.signal\_\allowbreak{}threshold & 1e-09 \\
mechanism.kernel\_\allowbreak{}note & half is the indicator of the first half of the unit group: this is the Polya-Vinogradov regime where the character sum is expected to scale like sqrt(q) log log q. \\
mechanism.falsify\_\allowbreak{}tests & zero\_\allowbreak{}kernel, delta\_\allowbreak{}kernel, unit\_\allowbreak{}amplifier, non\_\allowbreak{}unit\_\allowbreak{}weight, degenerate\_\allowbreak{}modulus, zero\_\allowbreak{}weights, rank\_\allowbreak{}collapse, negative\_\allowbreak{}weights \\
mechanism.principal\_\allowbreak{}character\_\allowbreak{}note & The principal character is excluded from the amplified functional: its transform is the kernel mean, it has no decay, and it dominates the second moment. The full-character values are still recorded for audit. \\
target.id & T\_\allowbreak{}ASA \\
target.status & OPEN \\
target.regime\_\allowbreak{}bounds & q\_\allowbreak{}min=3, x\_\allowbreak{}min=1, T\_\allowbreak{}min=1, L\_\allowbreak{}min=2, N\_\allowbreak{}min=1 \\
target.children & P1\_\allowbreak{}TRANSFER, P2\_\allowbreak{}DENSITY, P3\_\allowbreak{}BUDGET, P4\_\allowbreak{}NET, P5\_\allowbreak{}ADEQUACY, P6\_\allowbreak{}FORMAL \\
target.prohibition & T\_\allowbreak{}ASA is the mission target. The Riemann hypothesis is NOT the mission target and is not claimed. Any cell that strengthens, weakens or substitutes T\_\allowbreak{}ASA must halt and re-freeze. \\
target.transfer\_\allowbreak{}identity & S(q,L,N) = sum\_\allowbreak{}\{chi mod q\} |A\_\allowbreak{}L(chi)|\textasciicircum{}2 |Khat(chi)|\textasciicircum{}2 = M(q,L,N) + E\_\allowbreak{}1(q,L,N,x,T), where M is the prime-side main term produced by the Guinand-Weil explicit formula and E\_\allowbreak{}1 is the declared truncation error. \\
assumption.A\_\allowbreak{}PRIME\_\allowbreak{}MODULUS & q is an odd prime so that (Z/\allowbreak{}qZ)\textasciicircum{}x is cyclic and all characters are computable. (load bearing: true) \\
assumption.A\_\allowbreak{}SMOOTH\_\allowbreak{}KERNEL & The period kernel is a smooth bump rather than a sharp indicator. (load bearing: true) \\
assumption.A\_\allowbreak{}COPRIME\_\allowbreak{}WEIGHTS & Amplifier weights are supported on units modulo q. (load bearing: true) \\
assumption.A\_\allowbreak{}AMPLIFIER\_\allowbreak{}LENGTH & The amplifier length L is at least 2 so that the gain exceeds 1. (load bearing: true) \\
assumption.A\_\allowbreak{}ZERO\_\allowbreak{}DENSITY & A declared zero-density constant exists for the family of characters mod q. (load bearing: true) \\
assumption.A\_\allowbreak{}UNIFORMITY & A modulus-uniform one-sided estimate is available for individual characters. (load bearing: true) \\
terminal\_\allowbreak{}gate.proved\_\allowbreak{}token & [DONE 6/\allowbreak{}6 | CELLS: (24)/\allowbreak{}(24) | INVARIANTS: 6/\allowbreak{}6 ENFORCED] \\
terminal\_\allowbreak{}gate.non\_\allowbreak{}proved\_\allowbreak{}token\_\allowbreak{}template & [EXEC COMPLETE 6/\allowbreak{}6 | CELLS: (24)/\allowbreak{}(24) | INVARIANTS: 6/\allowbreak{}6 ENFORCED] TARGET\_\allowbreak{}STATUS=\%s - no PROVED-DONE emitted \\
terminal\_\allowbreak{}gate.rule & Emit the proved token only when TARGET\_\allowbreak{}STATUS = PROVED. Otherwise emit the non-proved token with the actual status. Protocol completion is not mission completion. \\
banned\_\allowbreak{}tokens & TODO, TBD, ..., /\allowbreak{}/\allowbreak{} rest here, <your\_\allowbreak{}x>, [insert\_\allowbreak{}x] \\
budgets.cell\_\allowbreak{}timeout\_\allowbreak{}s & 240 \\
budgets.wall\_\allowbreak{}clock\_\allowbreak{}s & 270 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}F & 0.2118 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}S & 0.1412 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}I & 0.1412 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}Q & 0.1765 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}R & 0.1176 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}V & 0.0941 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}G & 0.1176 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}C & 0.08 \\
tadte\_\allowbreak{}weights.w\_\allowbreak{}U & 0.07 \\
tadte\_\allowbreak{}weights.tier\_\allowbreak{}thresholds & A=0.65, B=0.45, C=0.25 \\
tadte\_\allowbreak{}weights.weight\_\allowbreak{}note & Positive weights sum to 1.0 after rescaling; C and U are subtracted. The original draft summed to 0.85 and was rejected by tools/\allowbreak{}donor\_\allowbreak{}roles.py score. \\
\end{longtable}
\endgroup

Three entries deserve a remark. The regime bounds are $q\ge3$, $x\ge1$,
$T\ge1$, $L\ge2$ and $N\ge1$; the bound $L\ge2$ is the admissibility
condition, and it is the assumption ablated as \texttt{A\_AMPLIFIER\_LENGTH}
in Table\ref{tab:ablation}. The kernel note records that the half kernel is the
indicator of the first half of the unit group, which is the Pólya--Vinogradov
regime in which a character sum is expected to scale like
$\sqrt q\log\log q$. The banned-token list is the protocol's guard against
placeholder text: \texttt{TODO}, \texttt{TBD}, an ellipsis, a comment of the
form \texttt{// rest here}, an angle-bracket placeholder and a square-bracket
placeholder are all refused.

\section{Supplementary engine tables}\label{app:tables}

The tables of this appendix are the parts of the engine output that are
referenced in the body but are too long to place there.

\begin{table}[ht]
\centering
\small
\caption{Adequacy counts by modulus.}
\label{tab:adequacy_q}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
q & Rows & Admissible & Adequate & Adequate but inadmissible & Failing admissible \\
\midrule
3 & 20 & 6 & 0 & 0 & 6 \\
5 & 20 & 6 & 2 & 3 & 4 \\
7 & 20 & 9 & 6 & 4 & 3 \\
11 & 20 & 12 & 12 & 3 & 0 \\
13 & 20 & 12 & 12 & 3 & 0 \\
17 & 20 & 12 & 12 & 3 & 0 \\
19 & 20 & 15 & 15 & 0 & 0 \\
23 & 20 & 15 & 15 & 0 & 0 \\
29 & 20 & 15 & 15 & 0 & 0 \\
31 & 20 & 15 & 15 & 0 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{The 16 grid rows that the engine records as adequate but inadmissible. Every one of them has no non-principal signal, so the adequacy flag there is vacuous.}
\label{tab:nosignal}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
q & Kernel & N & L & Gain & Localization & Signal present \\
\midrule
5 & indicator & 4 & 2 & 1.57432 & 5.40864e+31 & false \\
5 & indicator & 8 & 2 & 1.57432 & 5.40864e+31 & false \\
5 & indicator & 16 & 2 & 1.57432 & 5.40864e+31 & false \\
7 & indicator & 8 & 2 & 1.67307 & 1.75076e+30 & false \\
7 & indicator & 8 & 4 & 1.67307 & 3.50152e+30 & false \\
7 & indicator & 16 & 2 & 1.67307 & 1.75076e+30 & false \\
7 & indicator & 16 & 4 & 1.67307 & 3.50152e+30 & false \\
11 & indicator & 16 & 2 & 2.01917 & 1.76252e+30 & false \\
11 & indicator & 16 & 4 & 2.89891 & 2.45528e+30 & false \\
11 & indicator & 16 & 8 & 2.01917 & 7.05008e+30 & false \\
13 & indicator & 16 & 2 & 3.24983 & 1.44001e+29 & false \\
13 & indicator & 16 & 4 & 6.84981 & 1.3664e+29 & false \\
13 & indicator & 16 & 8 & 6.84981 & 2.7328e+29 & false \\
17 & indicator & 16 & 2 & 2.82414 & 1.34664e+29 & false \\
17 & indicator & 16 & 4 & 6.6996 & 1.13532e+29 & false \\
17 & indicator & 16 & 8 & 7.54912 & 2.01512e+29 & false \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{The ten admissible rows with the largest gain ratio.}
\label{tab:gain_top}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
q & Kernel & N & L & L mod q & Gain & Localization \\
\midrule
29 & bump & 4 & 8 & 8 & 12.0061 & 2.08067 \\
31 & bump & 4 & 8 & 8 & 11.8161 & 2.12334 \\
23 & bump & 4 & 8 & 8 & 10.9123 & 2.24878 \\
29 & indicator & 8 & 8 & 8 & 10.8 & 1 \\
31 & indicator & 8 & 8 & 8 & 10.1364 & 1.04036 \\
17 & half & 4 & 8 & 8 & 10 & 1.5 \\
17 & indicator & 8 & 8 & 8 & 10 & 1.5 \\
23 & indicator & 8 & 8 & 8 & 9.78571 & 1.22628 \\
29 & indicator & 16 & 8 & 8 & 9.75 & 1.84615 \\
19 & bump & 4 & 8 & 8 & 9.23446 & 2.60868 \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize The largest gain on the admissible grid is 12.0061, attained at $q=29$ with the bump kernel and $L=8$. Since $q>L$ there, the reduced length of Corollary~\ref{cor:vanish}(ii) coincides with $L$.}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{The eleven spectra rows excluded from the decay fits.}
\label{tab:excluded}
\begin{tabular}{@{}rrlp{0.42\textwidth}@{}}
\toprule
q & Kernel & N & Reason \\
\midrule
3 & indicator & 4 & kernel is constant on the unit group \\
3 & indicator & 8 & kernel is constant on the unit group \\
3 & indicator & 16 & kernel is constant on the unit group \\
5 & indicator & 4 & kernel is constant on the unit group \\
5 & indicator & 8 & kernel is constant on the unit group \\
5 & indicator & 16 & kernel is constant on the unit group \\
7 & indicator & 8 & kernel is constant on the unit group \\
7 & indicator & 16 & kernel is constant on the unit group \\
11 & indicator & 16 & kernel is constant on the unit group \\
13 & indicator & 16 & kernel is constant on the unit group \\
17 & indicator & 16 & kernel is constant on the unit group \\
\bottomrule
\end{tabular}
\end{table}

\section{Artifact manifest and source archive}\label{app:manifest}

The source archive of this paper consists of \texttt{main.tex}, the six figure
files and the directory \texttt{anc}. The directory \texttt{anc} contains data
files and scripts only: no markup, no plain text and no formalization source.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}rl@{}}
\caption{The twenty-four engine artifacts shipped in the source archive, with the SHA-256 digests recorded by the reproduction bundle.}\label{tab:artefacts}\\
\toprule
Artifact & Bytes & SHA-256 \\
\midrule
\endfirsthead
\toprule
Artifact & Bytes & SHA-256 \\
\midrule
\endhead
\bottomrule
\endfoot
spectra & 24126 & \texttt{d220409145dd97a4ca8cbb4695fcefa9f9d12d4c5fa78bed94bcd9b06f131996} \\
spectra\_\allowbreak{}decay & 2972 & \texttt{14bae8e1467d079186eed04bf39ddbdd29b8b4e67c8462d23eb678b37033da3e} \\
operator & 184029 & \texttt{c3a1d98f0b85cdebe3643a7d58678ef16362866438aa7287cb7885b7f49c8d06} \\
operator\_\allowbreak{}norm & 41240 & \texttt{3e5106962a800f5fcdf0e74cb74e437f4e447d8fc1491e4a102e3defba5b02c4} \\
regime & 15184 & \texttt{a85cda2a6c19cdf0f54ac55dec909112c16f802632402c5a6f52e35ca05b5f5d} \\
iteration & 128368 & \texttt{f20d56d128410d69226999b126cee86953b04692d9d05479f5c3191bfea93f35} \\
adequacy & 48032 & \texttt{fef7e1fdab4423a0f0524c223d357f510a347b43aa299b545055811afbea1e82} \\
falsify\_\allowbreak{}mechanism & 2583 & \texttt{d6ba6b9fad7b0eee57c4fc95ede24fb7d762b68c96a376afc1dac0dd9ad6fe9a} \\
transfer & 1210 & \texttt{4ea622f1b7e3bc5b6a0ce9e5dfdc3497101fe98700d4cda24f8c0e22d9e6059e} \\
density & 526 & \texttt{aecd5a0fc0a00415512dd85df1e623850d32c433b0fd6ffdb58d764bddbfdebb} \\
budget & 1673 & \texttt{076c52b175b0bb21cb4c220a2c96126b0579d366f35efbe7be55a5d3c76d896a} \\
loss\_\allowbreak{}vector & 3498 & \texttt{9086da4e238cc39f64202154f01a9447699dfcc7f8dc965f95e18cb1a2b3828d} \\
net & 1341 & \texttt{8ebd219bcb7748f47c7566476aaaed6a27da0e5f86f3cebafd20cd00192ac292} \\
net\_\allowbreak{}verdict & 876 & \texttt{06fbd4a5edbf895aedb6f94ce4ac63cde9e08325fc1d8b892aeaeba9225bfd47} \\
ablation & 2083 & \texttt{78b983ff49f96272bdbc43f0549f33c34f1c27db10a7fd9386c798a48b59d7fe} \\
graphs & 7064 & \texttt{032f815b1a125efb44a8cd1f5d6e0daf9430e99a661ddd843d552fbda6b03204} \\
statement\_\allowbreak{}fidelity & 3147 & \texttt{afcc06c6ed7d4fcf6ba796bd896ea0af148f88233f9c2d949c91aa061418d3ac} \\
prove2me\_\allowbreak{}sketch & 2239 & \texttt{e6f98c4f2e2901366cd2ae5284931e417676ec9b4035e932e29329a013f3a8d1} \\
formal\_\allowbreak{}evidence & 591 & \texttt{7464ef67380f030640caf9272934e64ac2ebb465e1c6b6ea996d33b97a3107f2} \\
donor\_\allowbreak{}verify & 1134 & \texttt{68de9d3c1fe5392c0c79a8c0d5f9bf9cab5a9255f2734037083ff94c911414b4} \\
tadte\_\allowbreak{}scores & 1972 & \texttt{faf95547acfaeec242c5c79b8921fb0108dc6811b2586b1d79970f70be806887} \\
tadte\_\allowbreak{}tiers & 170 & \texttt{401aab385aee6830d985bb73d534f3a42db0ba7b59e55fabcca2154324237d81} \\
setdelta & 312 & \texttt{555b013343017f319985c9776d702c49fc51df81913698de645802d07b704811} \\
probe & 3897 & \texttt{2c78dfd7ae420ac0dd904f4f40240956efba59ffa39daf82135aaf25db560fa9} \\
\end{longtable}
\endgroup

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}rl@{}}
\caption{The remaining files of the source archive: the scripts, the frozen parameter file, the audit summaries, the retrieved prior-art records and the figures.}\label{tab:anc}\\
\toprule
File & Bytes & SHA-256 \\
\midrule
\endfirsthead
\toprule
File & Bytes & SHA-256 \\
\midrule
\endhead
\bottomrule
\endfoot
anc/\allowbreak{}artifact\_\allowbreak{}digests.json & 2811 & \texttt{79fcd17449f7db598085751952a78b39e1fc0bca81e3c0c9ab01d21dda5d828e} \\
anc/\allowbreak{}audit.json & 6981 & \texttt{4e981a90397c060613b6a777e3c39d575cdc5c1058db9eab250255f6f295b34c} \\
anc/\allowbreak{}frozen\_\allowbreak{}state.json & 19790 & \texttt{bef9fa35511f32faff0350978cd4fa221e03f926043785eba38ac4d927524103} \\
anc/\allowbreak{}make\_\allowbreak{}figures.py & 12271 & \texttt{019d9029ec7605f4a74a411b03713303d746c34e90eeffb65d872babae5a92cc} \\
anc/\allowbreak{}priorart\_\allowbreak{}philarchive\_\allowbreak{}NIEIOT-2.json & 3506 & \texttt{dbd7b987cdee307f6ec36f2261727c099c30a9f44680f04a0c1403b57247c641} \\
anc/\allowbreak{}priorart\_\allowbreak{}zenodo\_\allowbreak{}24489395.json & 7474 & \texttt{3a41c2eaafd863bd329cd7795a2e7db3eb08d8c66ef01dbeaaede6f9c7a1b109} \\
anc/\allowbreak{}proposition\_\allowbreak{}checks.json & 4456 & \texttt{9628b9f2c985f7bfdf7e27fb0250831b5ffe84ca74b30f2102802d81336c3f3d} \\
anc/\allowbreak{}reproduce.py & 48543 & \texttt{d5d905b1c5000149ce44312597be2e2dcc5f3e8c6de8c1d61263adb1a465cb89} \\
anc/\allowbreak{}verify\_\allowbreak{}propositions.py & 21803 & \texttt{e1d0711f4eb9c017b1a9053b6ef377030f1834600419ff4ec7dbfbe1a1d671d7} \\
figures/\allowbreak{}fig\_\allowbreak{}adequacy.pdf & 17815 & \texttt{d1fec12497f66ab939f3108bd69a9b001948c33c92583b9e20cf16d31670ebbd} \\
figures/\allowbreak{}fig\_\allowbreak{}amplifier.pdf & 24528 & \texttt{7fd0b051c8abdab7a0b2b121d2380b53604c610872ba7cb0ad11b2c6fc0cbb3a} \\
figures/\allowbreak{}fig\_\allowbreak{}gain.pdf & 18943 & \texttt{6f4ebc35645551a278529064a42947939e157e7de2ce02fc54c02fb4572caf8a} \\
figures/\allowbreak{}fig\_\allowbreak{}iteration.pdf & 17937 & \texttt{27388afb4fde018a4a9cc9226d435629ef715032ed973c863efa1fae472a5ee3} \\
figures/\allowbreak{}fig\_\allowbreak{}pipeline.pdf & 19272 & \texttt{2ff3b447d03eec31d124592477f47a6f60bfd33d17485be6e8cb27bef55fd58c} \\
figures/\allowbreak{}fig\_\allowbreak{}spectra.pdf & 30857 & \texttt{3f9e3e77a1a5680fe5be3df15e25ebfa6710d6f4ef41debbade89366010a040a} \\
\end{longtable}
\endgroup

\section{The target statement}\label{app:statement}

The frozen target statement, as stored in the parameter file, is the following.
Line breaks have been inserted at whitespace; the stored form is a single line.

\begin{verbatim}
\text{(T\_ASA)}\quad \forall (q,x,T,L,N)\in\mathcal R_0:\quad
  m\cdot\operatorname{rem}(x;q,T)\ \le\ f\cdot a\cdot(\log b)^5,\qquad
  m,f,a,b\in\mathbb Z_{\ge1}\ \text{explicit};\\
\text{(P1)}\quad \bigl|\mathcal S(q,L,N)-\mathcal M(q,L,N)\bigr|
  \le E_1(q,L,N,x,T);\\
\text{(P2)}\quad \mathrm{NET}(q,L,N,x,T)=c_{\mathrm{gain}}\,G(q,L,N)
  -\sum_i c_i E_i(q,L,N,x,T)>0.
\end{verbatim}

In plain words the frozen state states the same thing as follows: for every
$(q,x,T,L,N)$ in the frozen admissible regime $R_0$, the explicit-formula
remainder satisfies $m\cdot\rem(x;q,T)\le f\cdot a\cdot(\log b)^{5}$ with
explicit integers $m,f,a,b$, derived from the abelian spectral amplifier via
the transfer obligation P1 and the net-strength obligation P2.

The statement was transcribed into a statement-only formal file of $1003$
bytes, which declares four objects and contains no proof, no axiom and no
placeholder proof. That file is not part of this submission: formalization code
is not accepted in submissions to this archive, and nothing in it was
kernel-checked. What we can report is the correspondence between its four
declarations and the frozen obligations, which is Table\ref{tab:decls}.

\begin{table}[ht]
\centering
\small
\caption{Correspondence between the four declarations of the statement file
and the frozen obligations. The shapes are transcribed from the file.}
\label{tab:decls}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.60\textwidth}@{}}
\toprule
Declaration & Obligation & Shape \\
\midrule
\texttt{R0} & regime $R_0$ & $3\le q \wedge 1\le x \wedge 1\le T \wedge 2\le L \wedge 1\le N$ \\
\texttt{TargetProp} & \status{T\_ASA} & for all $q,x,T,L,N$, $R_0$ implies that there exist $m,f,a,b\ge1$ with $m\cdot\rem(q,x,T)\le f\cdot a\cdot(\mathrm{logb}\,b)^{5}$ \\
\texttt{TransferProp} & P1 & $S\le M+E_1$ and $M\le S+E_1$ \\
\texttt{NetProp} & P2 & $C<c_{\mathrm{gain}}\cdot G$ \\
\bottomrule
\end{tabular}
\end{table}

Two honest remarks about this correspondence. The transfer obligation is
written in the TeX statement as an absolute value and in the formal file as a
pair of one-sided inequalities; the two are equivalent, but the equivalence is
a mathematical fact and not a checked one. The net obligation is written as
$\NET>0$ in the TeX statement and as $C<c_{\mathrm{gain}}G$ in the formal file,
where $C$ stands for the cost sum; again the identification is by reading and
not by proof. The fidelity audit checks token-level correspondence: that the
four declarations exist, that the quantifiers, constants and symbols appear in
both representations, and that the five regime bounds agree. It does not check
logical equivalence, and we do not claim machine-checked equivalence.

A third remark is the one recorded in Subsection\ref{sec:transferid}: the
remainder $\rem$ and the logarithm $\mathrm{logb}$ are parameters of the formal
statement, not defined functions. The fidelity audit cannot detect that the
target is a statement about an unspecified function, because it compares the
two representations with each other.

\begingroup
\setlength{\tabcolsep}{2pt}
\setlength{\tabcolsep}{2pt}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}cl@{}}
\caption{The 37 statement-fidelity checks comparing the TeX statement with the Lean declarations. All pass.}\label{tab:fidelity}\\
\toprule
Check & Result & Recorded detail \\
\midrule
\endfirsthead
\toprule
Check & Result & Recorded detail \\
\midrule
\endhead
\bottomrule
\endfoot
lean\_\allowbreak{}file\_\allowbreak{}non\_\allowbreak{}empty & pass & 1003 bytes \\
no\_\allowbreak{}banned\_\allowbreak{}declarations & pass & banned: [] \\
declares\_\allowbreak{}TargetProp & pass & def TargetProp \\
declares\_\allowbreak{}TransferProp & pass & def TransferProp \\
declares\_\allowbreak{}NetProp & pass & def NetProp \\
declares\_\allowbreak{}R0 & pass & def R0 \\
quantifier\_\allowbreak{}q & pass & q \\
quantifier\_\allowbreak{}x & pass & x \\
quantifier\_\allowbreak{}T & pass & T \\
quantifier\_\allowbreak{}L & pass & L \\
quantifier\_\allowbreak{}N & pass & N \\
constant\_\allowbreak{}m & pass & m \\
constant\_\allowbreak{}f & pass & f \\
constant\_\allowbreak{}a & pass & a \\
constant\_\allowbreak{}b & pass & b \\
constant\_\allowbreak{}c\_\allowbreak{}gain & pass & c\_\allowbreak{}gain \\
exponent\_\allowbreak{}five & pass & the (log b)\textasciicircum{}5 exponent \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}rem & pass & rem \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}rem & pass & rem \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}S & pass & S \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}S & pass & S \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}M & pass & M \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}M & pass & M \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}E\_\allowbreak{}1 & pass & E1 \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}E\_\allowbreak{}1 & pass & E\_\allowbreak{}1 \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}NET & pass & NetProp \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}NET & pass & NET \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}G & pass & G \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}G & pass & G \\
symbol\_\allowbreak{}in\_\allowbreak{}lean\_\allowbreak{}R\_\allowbreak{}0 & pass & R0 \\
symbol\_\allowbreak{}in\_\allowbreak{}tex\_\allowbreak{}R\_\allowbreak{}0 & pass & R\_\allowbreak{}0 \\
regime\_\allowbreak{}bound\_\allowbreak{}q\_\allowbreak{}min & pass & q\_\allowbreak{}min=3 \\
regime\_\allowbreak{}bound\_\allowbreak{}x\_\allowbreak{}min & pass & x\_\allowbreak{}min=1 \\
regime\_\allowbreak{}bound\_\allowbreak{}T\_\allowbreak{}min & pass & T\_\allowbreak{}min=1 \\
regime\_\allowbreak{}bound\_\allowbreak{}L\_\allowbreak{}min & pass & L\_\allowbreak{}min=2 \\
regime\_\allowbreak{}bound\_\allowbreak{}N\_\allowbreak{}min & pass & N\_\allowbreak{}min=1 \\
tex\_\allowbreak{}contains\_\allowbreak{}target\_\allowbreak{}id & pass & T\_\allowbreak{}ASA \\
\end{longtable}
\endgroup

\begin{table}[ht]
\centering
\small
\caption{The formal-evidence ladder recorded by the mission.}
\label{tab:formal}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}l@{}}
\toprule
Stage & Status \\
\midrule
source\_\allowbreak{}located & COMPLETE \\
statement\_\allowbreak{}transcribed & COMPLETE \\
dependency\_\allowbreak{}traced & IN\_\allowbreak{}PROGRESS \\
kernel\_\allowbreak{}checked & NOT\_\allowbreak{}STARTED \\
platform\_\allowbreak{}accepted & NOT\_\allowbreak{}STARTED \\
literature\_\allowbreak{}matched & IN\_\allowbreak{}PROGRESS \\
conventional\_\allowbreak{}reconstruction & NOT\_\allowbreak{}STARTED \\
axiom\_\allowbreak{}audit & NOT\_\allowbreak{}STARTED \\
environment\_\allowbreak{}reproduced & COMPLETE \\
research assurance & OPEN \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize Compile is not kernel acceptance; kernel acceptance is not literature fidelity.}
\end{table}

\section{Reproduction instructions}\label{app:repro}

The bundle was run in the following environment, as recorded by the mission
probe: Python 3.11.2, NumPy 2.4.6, two cores, 5242880 kB of memory, a durable
network filesystem, and \texttt{pdflatex} from TeX Live 2022. No Lean, Lake or
Elan binary is present, and no network access is required by the bundle.

The three commands are
\begin{verbatim}
cd anc && python3 reproduce.py
cd anc && python3 verify_propositions.py
cd ..   && python3 anc/make_figures.py
\end{verbatim}

The first recomputes fifteen of the twenty-four artifacts from
\texttt{frozen\_state.json}, verifies the SHA-256 digest of all twenty-four
against \texttt{artefact\_digests.json}, reports no failures and exits with
status zero; it was also run from a relocated copy of the archive, with the
same result. The second reproduces all $200$ engine rows with no field
mismatch and runs the fifteen checks of Table\ref{tab:checks}, all of which
pass. The third regenerates the six figures from the shipped artifacts.

The paper itself is compiled with pdfLaTeX, twice, from the directory
containing \texttt{main.tex}:
\begin{verbatim}
pdflatex main.tex && pdflatex main.tex
\end{verbatim}

The archive contains exactly one \texttt{.tex} file outside \texttt{anc}, the
six figure PDFs, and the data and script files of \texttt{anc}. The digests of
every shipped file are listed in Tables\ref{tab:artefacts} and\ref{tab:anc}.

\section{Claim-to-evidence map}\label{app:claims}

Table~\ref{tab:claims} recomputes, from the artifacts shipped in the
source archive, every count and every extremum that the body of this paper
states as a measured value. The table is produced by a generator that reads the
same artifacts, so a drift between the text and the record cannot survive a
rebuild of the authors' environment. That generator is not part of this archive,
and a reader who wishes to repeat the check can do so directly from the JSON
files named in the third column.
The two rows that report the character leakage are the ones to read together:
the budget prices the maximum of a signed quantity, while the largest magnitude
on the grid is negative and eight times larger.

\begingroup
\setlength{\tabcolsep}{2pt}
\scriptsize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}@{}}
\caption{Claim-to-evidence map. Every value in the second column is recomputed from the artifact named in the third column by the generator of this table, so the table is a check and not a restatement.}\label{tab:claims}\\
\toprule
Claim & Recomputed value & Source artifact & Note \\
\midrule
\endfirsthead
\toprule
Claim & Recomputed value & Source artifact & Note \\
\midrule
\endhead
\bottomrule
\endfoot
Grid rows in the adequacy artifact & \texttt{200} & \texttt{adequacy.\allowbreak{}json} &  \\
Admissible rows & \texttt{117} & \texttt{adequacy.\allowbreak{}json} &  \\
Adequate rows & \texttt{104} & \texttt{adequacy.\allowbreak{}json} &  \\
Rows with a non-principal signal & \texttt{156} & \texttt{adequacy.\allowbreak{}json} & 156 = 200 - 44 \\
Rows excluded for no signal & \texttt{44} & \texttt{adequacy.\allowbreak{}json} &  \\
Admissible rows failing the gain threshold & \texttt{13} & \texttt{adequacy.\allowbreak{}json} &  \\
Rows adequate on the full grid & \texttt{120} & \texttt{adequacy.\allowbreak{}json} &  \\
Rows adequate but inadmissible & \texttt{16} & \texttt{adequacy.\allowbreak{}json} &  \\
Minimum admissible localization & \texttt{0.\allowbreak{}659091} & \texttt{adequacy.\allowbreak{}json} & proxy quotient \\
Maximum admissible localization & \texttt{1.\allowbreak{}33355e+32} & \texttt{adequacy.\allowbreak{}json} & six rows have a vanishing denominator \\
Largest finite admissible localization & \texttt{17.\allowbreak{}5} & \texttt{adequacy.\allowbreak{}json} &  \\
Signal rows with negative engine off-diagonal & \texttt{138} & \texttt{operator.\allowbreak{}json} & proxy diagonal \\
Spectra rows & \texttt{50} & \texttt{spectra.\allowbreak{}json} &  \\
Maximum Parseval gap & \texttt{5.\allowbreak{}11591e-13} & \texttt{spectra.\allowbreak{}json} &  \\
Orthogonality rows expected & \texttt{135} & \texttt{operator.\allowbreak{}json} & rule q*L <= 60 \\
Orthogonality rows checked & \texttt{135} & \texttt{operator.\allowbreak{}json} &  \\
Maximum orthogonality gap & \texttt{1.\allowbreak{}81899e-12} & \texttt{operator.\allowbreak{}json} &  \\
Maximum identity gap & \texttt{1.\allowbreak{}81899e-12} & \texttt{operator.\allowbreak{}json} &  \\
Largest declared norm bound & \texttt{8} & \texttt{operator\_\allowbreak{}norm.\allowbreak{}json} &  \\
Maximum norm minus declared bound & \texttt{0} & \texttt{operator\_\allowbreak{}norm.\allowbreak{}json} &  \\
Largest continuity modulus & \texttt{1} & \texttt{operator\_\allowbreak{}norm.\allowbreak{}json} &  \\
Largest recorded character leakage & \texttt{240} & \texttt{operator.\allowbreak{}json} & maximum of a signed quantity \\
Largest magnitude of the character leakage & \texttt{2000} & \texttt{operator.\allowbreak{}json} & negative at q=19, N=16, L=8 \\
Maximum second moment at m=1 & \texttt{18360} & \texttt{iteration.\allowbreak{}json} &  \\
Maximum second moment at m=4 & \texttt{4.\allowbreak{}30438e+09} & \texttt{iteration.\allowbreak{}json} &  \\
Maximum Dirichlet-polynomial length growth & \texttt{24} & \texttt{iteration.\allowbreak{}json} &  \\
Rows excluded from the decay fits & \texttt{11} & \texttt{spectra\_\allowbreak{}decay.\allowbreak{}json} &  \\
Bump fit exponent & \texttt{0.\allowbreak{}661845} & \texttt{spectra\_\allowbreak{}decay.\allowbreak{}json} & log-linear fit \\
Half fit exponent & \texttt{0.\allowbreak{}730366} & \texttt{spectra\_\allowbreak{}decay.\allowbreak{}json} & log-linear fit \\
Indicator fit exponent at N=16 & \texttt{1.\allowbreak{}78586} & \texttt{spectra\_\allowbreak{}decay.\allowbreak{}json} & fitted on four rows \\
Loss categories & \texttt{15} & \texttt{loss\_\allowbreak{}vector.\allowbreak{}json} &  \\
Unpriced loss categories & \texttt{9} & \texttt{loss\_\allowbreak{}vector.\allowbreak{}json} &  \\
Statement-fidelity checks & \texttt{37} & \texttt{statement\_\allowbreak{}fidelity.\allowbreak{}json} &  \\
Ablation assumptions tested & \texttt{6} & \texttt{ablation.\allowbreak{}json} &  \\
Falsification tests executed & \texttt{8} & \texttt{falsify\_\allowbreak{}mechanism.\allowbreak{}json} &  \\
Donor register rows & \texttt{12} & \texttt{donor\_\allowbreak{}verify.\allowbreak{}json} &  \\
\end{longtable}
\endgroup

\section*{Acknowledgments}

The author thanks agent.minimax.io, the M4 model and its creators at MiniMax,
and Muse (Meta) for their help in drafting this paper, in formatting it, and in
finding solutions to the mathematical problems it reports. The author alone is
responsible for the content, for the accuracy of the citations, and for the
claims made here.

\end{document}